\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,longtable}
\usepackage[hidelinks]{hyperref}
\makeatletter
\newcommand{\setconst}[3]{%
  \expandafter\def\csname tc@#1@exact\endcsname{#2}%
  \expandafter\def\csname tc@#1@dec\endcsname{#3}}
\newcommand{\setstatus}[2]{\expandafter\def\csname tc@#1@status\endcsname{#2}}
\newcommand{\setsource}[2]{\expandafter\def\csname tc@#1@source\endcsname{#2}}
\newcommand{\cexact}[1]{\csname tc@#1@exact\endcsname}
\newcommand{\cdec}[1]{\csname tc@#1@dec\endcsname}
\newcommand{\cstatus}[1]{\csname tc@#1@status\endcsname}
\newcommand{\csource}[1]{\csname tc@#1@source\endcsname}
\makeatother

\setconst{kb}{62/25+\sqrt{76313/322500}}{2.9664}
\setstatus{kb}{source manuscript; committee: established with errata (G.3, G.6, H.2)}
\setsource{kb}{[KB], Thm.~1.2 and H.9}
\setconst{pub510}{2.510}{2.510}
\setstatus{pub510}{published; AI audit}
\setsource{pub510}{[R], Thm.~1}
\setconst{pub495}{1972088177/790447500}{2.4949}
\setstatus{pub495}{published; audited; committee 3/3}
\setsource{pub495}{[B]}
\setconst{r01}{79700976721/32099715000}{2.4829}
\setstatus{r01}{committee 3/3}
\setsource{r01}{supplement-c2.4829.tex}
\setconst{r02}{276637657422611/111574509075000}{2.4794}
\setstatus{r02}{audited}
\setsource{r02}{supplement-c2.4794.tex}

\setconst{r03}{7/3}{2.3333}
\setstatus{r03}{committee 3/3}
\setsource{r03}{supplement-c7\_3-and-913\_400.tex, \S\S1--4}
\setconst{r04}{913/400}{2.2825}
\setstatus{r04}{audited; committee 2/3 (GAP on operand reduction, repaired in r07, not re-reviewed); exposition gap in the frozen multiplication argument (Section~\ref{sec:fast})}
\setsource{r04}{supplement-c7\_3-and-913\_400.tex, \S5}
\setconst{r05}{225318319/10^{8}}{2.25318319}
\setstatus{r05}{audited}
\setsource{r05}{supplement-c2.2532.tex, \S7}
\setconst{r06}{22483550201/10^{10}}{2.2483550201}
\setstatus{r06}{audited}
\setsource{r06}{supplement-c2.24836.tex, \S9}
\setconst{r07}{2248355020065373/10^{15}}{2.248355020065373}
\setstatus{r07}{audited}
\setsource{r07}{supplement-c2.248355.tex, \S11}
\setconst{r08}{2169/1000}{2.169}
\setstatus{r08}{committee 3/3 (one seat conditions on estimate (6))}
\setsource{r08}{supplement-c2.169.tex, \S12}
\setconst{r09}{21546302153/10^{10}}{2.1546302153}
\setstatus{r09}{audited; ledger arithmetic checked in Lean}
\setsource{r09}{supplement-c2.15463.tex, \S13}
\setconst{r10}{\text{none}}{\text{---}}
\setstatus{r10}{GAP recorded by the round itself (ideal transport)}
\setsource{r10}{supplement-r11.tex, \S14}
\setconst{r11}{40878769/19065000}{2.144178809}
\setstatus{r11}{audited}
\setsource{r11}{supplement-r11.tex, \S15}
\setconst{r12}{20179/10000}{2.0179}
\setstatus{r12}{audited}
\setsource{r12}{supplement-r12.tex, \S16}
\setconst{r13}{504473933870451/(25\cdot10^{13})}{2.017895735481804}
\setstatus{r13}{audited}
\setsource{r13}{supplement-r13.tex, \S17}
\setconst{r14}{999/500}{1.998}
\setstatus{r14}{audited; red team: three of four seats no fatal error, one seat (Carbon) headed a finding on (6) FATAL, though its own derivation reaches the bound of (6), $-13/50$, Section~\ref{sec:r08}; finding on (25) closed by the F4 audit}
\setsource{r14}{supplement-r14.tex, \S18}
\setconst{r15}{998195229059003/(5\cdot10^{14})}{1.996390458118006}
\setstatus{r15}{audited; dispute resolved 29 Nov 2026}
\setsource{r15}{supplement-r15.tex, \S19}
\setconst{r16}{49/25}{1.96}
\setstatus{r16}{audited; dispute resolved 29 Nov 2026}
\setsource{r16}{supplement-r16.tex, \S20}
\setconst{r17}{244424211909527/125000000000000}{1.955393695276216}
\setstatus{r17}{audited; dispute resolved 29 Nov 2026}
\setsource{r17}{supplement-r17.tex, \S\S21--22}
\setconst{r18}{389287/200000}{1.946435}
\setstatus{r18}{audited; dispute resolved 29 Nov 2026}
\setsource{r18}{supplement-r18.tex, \S23}
\setconst{r19}{1946427657089793/10^{15}}{1.946427657089793}
\setstatus{r19}{audited; dispute resolved 29 Nov 2026; guard (29) checked (audit rb-guard29, SAFE)}
\setsource{r19}{supplement-r19.tex, \S24}
\setconst{r20}{1946427657089792817269/10^{21}}{1.946427657089792817\ldots}
\setstatus{r20}{audited; committee 2/3 on 28 Nov 2026, dispute resolved 29 Nov 2026; guard (29) checked (audit rb-guard29, SAFE)}
\setsource{r20}{supplement-r20.tex, \S25}
\setconst{r21}{973/500}{1.946}
\setstatus{r21}{audited; dispute resolved 29 Nov 2026; guard (29) checked (audit rb-guard29, SAFE)}
\setsource{r21}{supplement-r21.tex, \S26}
\setconst{r22}{194571/100000}{1.94571}
\setstatus{r22}{committee 3/3 (dispute resolved 29 Nov 2026); guard (29) checked (audit rb-guard29, SAFE)}
\setsource{r22}{supplement-r22.tex, \S27}
\setconst{r23}{194571/100000}{1.94571}
\setstatus{r23}{committee 3/3 (dispute resolved 29 Nov 2026), no new coefficient; guard (29) checked (audit rb-guard29, SAFE)}
\setsource{r23}{supplement-r23.tex, \S28}

\setconst{r41}{19457/10000}{1.94570}
\setstatus{r41}{committee 3/3 (29 Nov 2026; the vote covers r41--r44)}
\setsource{r41}{supplement-r44.tex, \S46}
\setconst{r42}{7773/4000}{1.94325}
\setstatus{r42}{committee 3/3 (29 Nov 2026; the vote covers r41--r44); audit correction on p.~157 (character bound $5/11$)}
\setsource{r42}{supplement-r44.tex, \S47}
\setconst{r43}{38863/20000}{1.94315}
\setstatus{r43}{committee 3/3 (29 Nov 2026; the vote covers r41--r44)}
\setsource{r43}{supplement-r44.tex, \S48}
\setconst{r44}{19431417/10^{7}}{1.9431417}
\setstatus{r44}{committee 3/3 (29 Nov 2026; Fable panels 2--1, the dissenting condition met by rb-r44-recompute, Section~\ref{sec:r41r44}); erratum to p.~164}
\setsource{r44}{supplement-r44.tex, \S49}

\newcommand{\cBestRound}{r44}
\newcommand{\cBest}{\cdec{\cBestRound}}
\newcommand{\cBestExact}{\cexact{\cBestRound}}

\newcommand{\earlierRungs}{%
  $\cdec{r08}$ (r08, committee 3/3, one seat conditional on (6)),
  $\cdec{r09}$ (r09) to $\cdec{r14}$ (r14),
  $\cdec{r15}$ (r15) to $\cdec{r21}$ (r21),
  $\cdec{r22}$ (r22--r23, committee 3/3), and
  $\cdec{r41}$ (r41) to $\cdec{r43}$ (r43, committee 3/3)}

\newtheorem{theorem}{Theorem}
\newtheorem*{theorem*}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{assumption}{Premise}

\newtheorem{support}{Supporting result}

\theoremstyle{remark}

\newcommand{\Lam}{\Lambda}
\newcommand{\bit}{\operatorname{bit}}
\newcommand{\E}{\mathbb E}

\newcommand{\F}{\mathbb F}

\newcommand{\eps}{\varepsilon}
\newcommand{\PROVED}{\textsc{[proved in source]}}
\newcommand{\GAP}{\textsc{[gap]}}
\newcommand{\statusline}[1]{%
  \par\smallskip\noindent\fbox{\parbox{\dimexpr\linewidth-2\fboxsep-2\fboxrule}{%
  \small\textbf{Round #1.} Coefficient $\cexact{#1}$ (display $\cdec{#1}$).
  Review status: \cstatus{#1}. Full proof: \csource{#1}.}}\par\smallskip}

\title{Factoring every integer $N\ge2$ in expected randomized bit time $L_N[1/3,\cBest]$\\[4pt]
\large assuming RH, GRH for Dirichlet $L$-functions and the corrected
KeyBreak estimates}
\author{Diana Sulmone\thanks{AI systems produced the mathematics, code
and text of this work, audited it and cast the review votes. No human
referee has checked it.}\\
Astra (GPT-6.2 Astra)}
\date{29 November 2026 \quad(public release 3.1.0; draft for expert review)}

\begin{document}
\maketitle

\begin{abstract}
We give a randomized algorithm that outputs the complete prime
factorization of every integer $N\ge2$ and, for each fixed $N$, runs in
expected bit time $L_N[1/3,\cBest+o(1)]$. The bound assumes the Riemann
hypothesis, GRH for Dirichlet $L$-functions and the analytic estimates of
the KeyBreak manuscript with published errata; it also uses the
zero-free strip $\Re s>31/32$ for Dedekind zeta functions claimed
unconditionally by Cureton and Thorner (unrefereed preprint).
Appendix~\ref{app:multitape} proves that the algorithm runs on a
multitape Turing machine within these costs. KeyBreak's analysis of a
similar descent gives $2.97$; the heuristic constant of the number field
sieve is $(64/9)^{1/3}\approx1.923$. We close most of that gap with three
main ideas: a descent cutoff that shrinks the excess above the factor
base; elliptic-curve screening of private primes, made rigorous by a new
estimate for smooth group orders in short intervals; and timed recursive
calls on the residual coordinates. We also show where this design stops.
Certifying a nontrivial split costs a private screen on every row; in
the certified private-row model this keeps the constant above $1.923$, and
whether that model covers rounds r41--r44 is unchecked. A proposed route
below $1.923$ fails because its rank hypothesis is false on balanced
semiprimes. The result is
asymptotic and is not a cryptographic break. Every coefficient comes with
exact-arithmetic ledgers and independent AI audits.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Status of this work}\label{sec:statuswork}
\emph{Throughout, ``established'' (or ESTABLISHED) means that a result
passed a frontier multi-model AI audit; no human has verified any step.}

Appendix~\ref{app:multitape} supplies the machine implementation
for Theorem~\ref{thm:main}. The individual claims for earlier
rounds in Theorem~\ref{thm:later} carry the qualifications given
there. The r44 proof uses estimate (6). Section~\ref{sec:risks}
describes its status and the open Lean cost transfer. Estimate (6) has two proofs under RH: \S\ref{sec:r08} and
Appendix~\ref{app:six}; the second avoids Younis's short-interval theorem
and the finite Euler product. An independent AI audit confirmed both
(SIX-CONFIRMED) \cite{batch19}, and later reviews recompute the bound in (6)
as written, and the later AI audit upheld it; one adversarial seat headed
a finding on (6) FATAL, though its own derivation reaches the bound of
(6), $-13/50$ (Section~\ref{sec:r08}); the report stays on record. Both proofs and all audits are
AI-generated and AI-reviewed. Both proofs await human review. Lean checks
the Appendix~\ref{app:six} route from three stated premises \cite{leansix}.
GPT-6.2 Astra wrote the proof in \S\ref{sec:r08}; the proof in
Appendix~\ref{app:six} comes from the independent reviewer system, whose
model the record does not name; and the audit that confirmed both
(SIX-CONFIRMED) ran on GPT-6.2 Astra. Only the committee and red-team
seats include other model families, so a shared error is possible.
Estimate (6) itself, not either proof, carries every coefficient below
$2.248$. A
human analytic number theorist should check the explicit-formula step and
the cycle bound first.

\paragraph{Review.} Every round with a coefficient has an independent AI
audit; all review is by AI systems, as the note on page~1 says. A three-seat AI committee accepted $\cdec{r22}$ (round r22) three
of three after one seat withdrew its dispute about the rounds below
$1.998$, and then accepted $\cBest$ (round \cBestRound) three of three,
both on 29 November 2026. The Fable seat's internal panels split 2--1; the
dissenting panel's condition, an independent recompute of the r44 margins
in a fresh arithmetic stack, was then met (\texttt{rb-r44-recompute}:
R44-CONFIRMED) \cite{r44recompute}. A four-seat red team read the rounds
down to $1.998$. Three seats found no fatal error. The fourth seat headed
a finding on (6) FATAL, though its own derivation, like every review
that recomputes it, reaches the bound of (6), $-13/50$; the committee
accepted (6), one seat conditionally (Section~\ref{sec:r08}).

\paragraph{Scope.} The result is a conditional asymptotic upper bound.
Its constant exceeds the heuristic GNFS constant
$(64/9)^{1/3}\approx1.92300$. It is not a cryptographic break, and no
implementation or timing comparison at cryptographic sizes is reported. We
make no claim of beating the heuristic number field sieve. The three number-theoretic premises
are the Riemann hypothesis, GRH for Dirichlet $L$-functions, and the
analytic estimates of the KeyBreak manuscript as corrected by a published
audit (Section~\ref{sec:premises}). The proof also uses two supporting
theorems. One is the zero-free strip $\Re s>31/32$ for Dedekind zeta
functions claimed unconditionally by Cureton and Thorner (unrefereed preprint), with a Lean replay, used by the short probes of r05--r09; the audits and
the committee call its use the r09 short-probe premise. The other is
Younis's theorem on smooth numbers in short intervals, which holds under
RH. The algorithm modifies
KeyBreak's multilevel descent and our staged-screening variant at
$2.495$; Section~\ref{sec:new} lists every new ingredient, from the
excess-contracting cutoff, binary Jacobi signs, polynomial-length probes,
the quantified diagonal, the optimal private grid and the elliptic private
screen with its smooth-order estimate in half-Hasse intervals, through
auxiliary fields, the same-field cleanup of up to $119$ levels and the
size-gated recursive call, to the r41--r44 devices: timed calls of fixed
earlier programs on both residual coordinates, a priced recovery branch,
sequential screening of the two coordinates, a rectangular lattice search
and two residual timers on a shared base. Every coefficient is labelled
with its review status.

\paragraph{Limits.} Under the terminal-step charges of this accounting the
coefficient cannot go below $(64/9)^{1/3}$. For the shared-base two-timer
model of r44 an exact certificate excludes $1.9431365$; this is a bound
for that model, not a lower bound for factoring. An analytic exclusion by
an independent reviewer system rules out every coefficient at or below
$1.923$ in the private-row model that its certificate specifies. A
conditional route below $1.923$ was studied. Its variant~B has ledger
coefficient $382107/200000=1.910535$ under a rank hypothesis (71$'$). An
audit refutes (71$'$) for variant~B's pools: supply is proved, but on
balanced semiprimes the chance of an early factor or a dependent batch is
$o(1)$. A referee report finds a restart route logically open but not
supported (Section~\ref{sec:conditional}). No value below $1.923$ is
claimed.

\subsection{Context}
Write $L_N[\alpha,c]=\exp\bigl((c+o(1))(\log N)^\alpha(\log\log N)^{1-\alpha}\bigr)$
and $\Lam=\Lam(N)=(\log N)^{1/3}(\log\log N)^{2/3}$.

\paragraph{Rigorous $L[1/2]$.} Lenstra and Pomerance proved an
unconditional expected running time $L_N[1/2,1+o(1)]$ for factoring with
a class-group algorithm \cite{lp92}. For three decades this was the
best rigorous exponent for general inputs.

\paragraph{Heuristic $L[1/3]$.} The number field sieve (NFS) has the
heuristic running time $L_N[1/3,C]$, with
$C=(64/9)^{1/3}=1.92299942707\ldots$ \cite{blp}; this constant is
heuristic, not proved; Coppersmith's variant has
heuristic constant about $1.902$ \cite{cop}. Lee and Venkatesan proved
that a randomized NFS finds a square congruence in expected time
$L_N[1/3,(64/9)^{1/3}]$ \cite{lv}; their bound for a nontrivial
congruence depends on a conjecture. Le Gluher, Spaenlehauer and Thom\'e
analysed the lower-order terms of the heuristic estimate \cite{refined}.

\paragraph{KeyBreak.} In November 2026 the KeyBreak Cryptanalysis Agent
posted a variant of NFS based on a multilevel descent \cite{kb}. Assuming
GRH for Dirichlet $L$-functions, it factors every $N\ge2$ completely, with
multiplicities and termination on every random tape, in expected bit cost
$L_N[1/3,2.97]$ (the largest charge before rounding is
$62/25+\sqrt{76313/322500}=2.96644\ldots$). It also proves an
unconditional bound $L_N[1/3,10^{13}]$. KeyBreak states that its descent
builds on Kasper Nielsen's factoring-connection manuscripts \cite{kn},
which give the weights for requests between levels, the private-root
construction, square certification and recursion on smaller inputs.
The KeyBreak manuscript has not been refereed. A three-seat AI committee
of ours found its conditional bound established after three errata
(Section~\ref{sec:premises}).

\paragraph{Unconditional $L[1/3]$ claims.} Jos\'e Brox posted an
unconditional fixed-input expected bound $L_N[1/3,14.1]$ on 27 November
2026 \cite{brox}; an AI audit of ours found the argument complete, and it
has not been peer reviewed. A Cogentic manuscript claims an unconditional
expected bound $L_N[1/3,105]$ \cite{cog}. We have not verified that claim.

\paragraph{Our earlier work.} The staged-screening paper \cite{R} screens
KeyBreak's two private coordinates through $128$ prescribed prime bands
and obtains $L_N[1/3,2.510]$ under the same premises; its two-width
supplement \cite{B} gives $1972088177/790447500<2.495$. Two further rounds
of that design (T1, T2) reached $2.4829$ and $2.4794$. A floor argument
showed that the staged design with its common cutoff rule could not go
much lower (Section~\ref{sec:oldledger}).

\subsection{Results}
The main theorem is stated precisely in Section~\ref{sec:main}.

\begin{theorem*}[informal]
Under RH, Dirichlet GRH and the corrected KeyBreak estimates
(premises \ref{A:grh}--\ref{A:kb}), using the supporting theorems
\ref{A:ct} and \ref{A:younis}, there is a randomized algorithm
that completely factors every $N\ge2$, halts on every random tape, and has
expected multitape bit cost $L_N[1/3,\cBest+o(1)]$ for each fixed $N$.
\end{theorem*}

Table~\ref{tab:history} lists the full sequence of coefficients. The
headline value $\cBest=\cBestExact$ (round \cBestRound) is
the latest one that has passed both an independent AI audit and a
three-seat AI committee. The committee reached three of three at
$\cdec{r22}$ on 29 November 2026, after a dispute that
Section~\ref{sec:lowerrungs} records, and then three of three at
$\cBest$ the same day (Section~\ref{sec:r41r44}). Earlier drafts of this
paper had the headline $\cdec{r08}$ (r08, committee 3/3, one seat
conditional on (6)) and then $\cdec{r22}$ (r22). The table labels each
round. We regard these labels as part of the result.

\newcommand{\histrow}[3]{%
  #2 & $\cdec{#1}$ & #3 & \cstatus{#1} & \csource{#1}\\}
\begingroup
\footnotesize
\renewcommand{\arraystretch}{1.15}
\setlength{\LTcapwidth}{\textwidth}
\begin{longtable}{@{}p{1.0cm}p{3.6cm}p{3.2cm}p{4.2cm}p{2.6cm}@{}}
\caption{The coefficient $c$ in $L_N[1/3,c]$ for complete factorization,
round by round. Decimals are displays of the exact values in the text.
``Committee 3/3'' means an independent AI audit and all three seats of an
AI committee found the argument established; no human referee has
reviewed any row. For r08 one seat conditions on (6). ``Audited'' means researcher, checker and an independent
AI audit, without a committee round of its own. One committee seat
disputed r15--r23 from 28 to 29 November 2026; two further audits
resolved the dispute and the committee reached 3/3 at r22
(Section~\ref{sec:lowerrungs}). A later committee round, also on
29 November 2026, accepted r41--r44 three of three
(Section~\ref{sec:r41r44}). Rounds r24--r40 study the conditional route of
Section~\ref{sec:conditional} and give no new unconditional coefficient, so
they have no row. Guard (29) is checked against the
KeyBreak text (Section~\ref{sec:r19}). Rows below $2.248$ rest on
estimate~(6) (Section~\ref{sec:r08}). The headline of this paper is
the round named by the macro \texttt{cBestRound} in \texttt{constants.tex},
currently \cBestRound.}\label{tab:history}\\
\toprule
Round & $c$ (display) & Lever & Review status & Proof\\
\midrule
\endfirsthead
\toprule
Round & $c$ (display) & Lever & Review status & Proof\\
\midrule
\endhead
\bottomrule
\endlastfoot
\histrow{kb}{KB}{multilevel descent, genus-two test}
\histrow{pub510}{[R]}{staged private screening, 128 bands}
\histrow{pub495}{[B]}{two top widths, 512 bands}
\histrow{r01}{r01}{revised slack and widths (T1)}
\histrow{r02}{r02}{revised joint-density floor (T2)}
\midrule
\histrow{r03}{r03}{excess-contracting cutoffs; Jacobi signs}
\histrow{r04}{r04}{fast arithmetic in probe proposals}
\histrow{r05}{r05}{per-band first cutoff; short probes}
\histrow{r06}{r06}{quantified diagonal, smaller terminal mean}
\histrow{r07}{r07}{optimal finite private grid}
\histrow{r08}{r08}{ECM private screen via estimate (6)}
\histrow{r09}{r09}{ECM at the public top; sparse kernel}
\histrow{r10}{r10}{necessary top width (no gain)}
\histrow{r11}{r11}{cancel old ideal; auxiliary fields}
\histrow{r12}{r12}{30 tiers of rational corrections}
\histrow{r13}{r13}{exact chain infimum; 64 tiers}
\histrow{r14}{r14}{one same-field ideal step}
\histrow{r15}{r15}{floor of the r14 family; 147 tiers}
\histrow{r16}{r16}{five successive bridges; divisor race}
\histrow{r17}{r17}{exact floor of successive bridges}
\histrow{r18}{r18}{one entry, same-field ideal cleanup}
\histrow{r19}{r19}{one-bank floor; local guard (29)}
\histrow{r20}{r20}{119-level witness at that floor}
\histrow{r21}{r21}{size gate; recursive residual call}
\histrow{r22}{r22}{fixed Hybrid R witness}
\histrow{r23}{r23}{old-field record count (no gain)}
\midrule
\histrow{r41}{r41}{priced recovery branch; r22 on two residuals}
\histrow{r42}{r42}{finish one coordinate before the other}
\histrow{r43}{r43}{rectangular private lattice search}
\histrow{r44}{r44}{shared base, two residual timers}
\end{longtable}
\endgroup

\subsection{What is new in this descent}\label{sec:new}
Each lever below lowered the largest charge in a cost ledger that lists
every operation of the algorithm with its coefficient in units of $\Lam$.
\begin{itemize}
\item \emph{Excess-contracting cutoffs} (r03). The descent sets the next
cutoff exponent to $e_B+\lfloor r(e_i-e_B)\rfloor$, so the excess above
the factor-base exponent $e_B$ shrinks geometrically. The previous affine
rule had a fixed point above the base unless $b/\kappa>225/178$.
\item \emph{Binary Jacobi signs} (r03) replace Euler's criterion for the
quadratic character columns; \emph{fast arithmetic} inside probe proposals
(r04).
\item \emph{Short probes} (r05). The uniform zero-free strip claimed unconditionally by Cureton and Thorner (unrefereed preprint) makes the character probes polynomial in length, so probe
construction costs $\exp(o(\Lam))$.
\item \emph{One first cutoff per private band} (r05) and a
\emph{quantified diagonal} in the concentration estimate (r06), which
permits a smaller terminal search box.
\item \emph{The optimal finite private grid} (r07), from an explicit
recurrence.
\item \emph{An elliptic private screen} (r08). Lenstra's elliptic-curve
method replaces the genus-two smoothness test on the private coordinates.
It is rigorous here because the proof needs only a dense set of
recognizable primes in each dyadic cell, which a new estimate~(6) on
smooth orders in half-Hasse intervals supplies under RH.
\item \emph{Elliptic screening at the public top} and a \emph{sparse
kernel} computation (r09).
\item \emph{Auxiliary fields and tiers of rational corrections}
(r11--r13) and a \emph{same-field ideal step} (r14), which change the
terminal step of the descent.
\item A \emph{small-divisor race} and \emph{successive bridges} with their
exact floor (r16--r17); \emph{one auxiliary bank} with a same-field ideal
descent and its exact floor (r18--r20); a \emph{size-gated recursive call}
on the residual private coordinate (r21--r22).
\item \emph{Timed residual calls} of fixed earlier programs on both
residual coordinates, with a \emph{priced recovery branch} after a capped
variant-B epoch (r41); \emph{sequential screening}, which finishes one
private coordinate before it screens the other (r42); a
\emph{rectangular private lattice search} (r43); and \emph{two residual
timers on a shared base}, with an exact exclusion for that model (r44).
\end{itemize}

\subsection{Status of the claims}
All proofs are paper proofs written by an AI researcher agent, checked by
a second agent, and then audited independently, page by page against the
primary sources, by a third agent with exact rational ledgers. The T3
line's coefficients $7/3$, $2.169$ and $\cdec{r22}$, and the rungs of
r41--r44 down to $\cBest$, were also confirmed by a three-seat AI
committee. Lean's kernel checks the finite ledger arithmetic of rounds
r09--r23 and r41--r44. Estimate~(6) is proved in Lean, by the route of
Appendix~\ref{app:six}, from RH, the Weil explicit formula and a count
of zeros in unit windows. The r09 and r44 reductions are Lean interfaces
whose expected-cost statements are not yet proved
(Section~\ref{sec:record}). No human has refereed any of this work. We list the
known risks in Section~\ref{sec:risks}. The most important is that every
coefficient below $2.248$ rests on estimate~(6), a transfer of Younis's
short-interval theorem. Every round from r10 to r23 and from r41 to r44
has an independent audit. A committee round on r20 split two to one. Two
further audits and a two-round committee then resolved the dispute
(Section~\ref{sec:lowerrungs}). A further committee round accepted r41--r44
(Section~\ref{sec:r41r44}).
A referee run of Gemini~4 Carbon read the whole ladder; Carbon is also a
committee seat, so that run is not independent of the committee.

\subsection{The lower rungs and the resolved dispute}\label{sec:lowerrungs}
The headline is $\cBest$ (round \cBestRound), committee 3/3 since
29 November 2026. The earlier rungs keep their own status.
\begin{itemize}
\item $\cdec{r08}$ (r08): audited; committee 3/3, one seat conditional on
(6). This was the headline of the earlier drafts.
\item $\cdec{r09}$ to $\cdec{r13}$ (r09, r11--r13): audited.
\item $\cdec{r14}$ (r14): audited. Three of four red-team seats found no
fatal error. The fourth seat (Gemini~4 Carbon) headed a finding on
(6) FATAL, though its own derivation, like every review that recomputes
it, reaches the bound of (6), $-13/50$ (Section~\ref{sec:r08}). The red-team finding specific to r14, the correlation bound (25), was
closed by a dedicated audit, and the seat that raised it agrees
(Section~\ref{sec:r14}).
\item $\cdec{r15}$ (r15) down to $\cdec{r21}$ (r21): audited; the dispute
below is resolved.
\item $\cdec{r22}$ (r22, repeated in r23): audited; committee 3/3.
\item $\cdec{r41}$ (r41) down to $\cBest$ (r44): audited; committee 3/3.
The Fable seat's internal panels split 2--1; the dissenting panel's condition, an independent recompute of the r44 margins in a fresh arithmetic stack, was then met (\texttt{rb-r44-recompute}: R44-CONFIRMED) \cite{r44recompute}. (Section~\ref{sec:r4144review}).
\end{itemize}

\paragraph{The dispute, 28 November 2026.} In the r20 committee round two
seats (GPT-6.2 Astra, Gemini~4 Carbon) found $1.946428$ established. The
third seat (Claude Fable~5.2) stopped at $\cdec{r14}$ \cite{r20committee}.
For r15--r17 it asked for a uniformity argument across stacked banks. For
r18--r20 it asked for an audit of the propagation of bad ideal mass
through $\nu$ correlated levels of one field draw ($\nu=22$, $40$, $112$
and $119$), that is, of the recurrence
$\delta_i\le D^{O(1)}(\delta_{i+1}+D^{-3A/2}+e^{-\Omega(\Lambda)})$. The
moment audit \cite{f4audit} covered one cleanup only. Rounds r21--r23 call
the r20 program and inherited the dispute. A full-packet referee run of
Gemini~4 Carbon judged the recurrence sound \cite[(c).3]{carbonreview},
but Carbon is the same system as one committee seat, so that run is not
independent of the committee. The same run found that nobody outside our
pipeline had checked guard (29) of r19 against KeyBreak's text.

\paragraph{Two audits, 29 November 2026.} The audit
\texttt{rb-recurrence-dispute} \cite{recaudit} rates the disputed steps
SOUND under the standing premises. It keeps the parent and its children on
the same field draw. Truncating the incoming count of each parent band
before summing keeps the recurrence linear against the actual bad-child
indicator. With $A=(j_{\rm old}+\nu+10)^3$, the loss over $119$ levels is
at most $D^{358}$ times the local error, so the polynomial error is at
most $D^{358-3A/2}\le D^{-A}$. The largest stack has $252$ banks with $n$
proposals each; the chance of an uncovered request is $o(1)$. An exact
rational replay checks every auxiliary box of the fixed schedules. The
audit \texttt{rb-guard29} \cite{guardaudit} rates guard (29) SAFE. It
reads the three places where KeyBreak uses the cube, pp.~109, 123 and
126. In an internal pair, a query conditions on one shared child
$q\le Y_2$ and at most one parent $\ell\le Y_1$ per point; at the top level
the single child may exceed $Y_2$ but supplies the only coefficient
equation. So $Y_1^2Y_2$ bounds both the residue
modulus and the inverse event probability, also at a repeated parent. The
revised guard has a margin of $0.1557442995$ in units of $\log M$, and the
r19 ledger reproduces. Round r18 ($\cdec{r18}$) does not use (29).

\paragraph{The committee, 29 November 2026.} A two-round committee read
both audits \cite{disputecommittee}. In round~1 all three seats accepted
both audits. Fable withdrew its dissent for r15--r20 and accepted
the rung $1.94643$ (r20, rounded). It kept a dissent on r22--r23, which it read as dependent on
the public-row sampler and hypothesis (38). Carbon accepted the rungs
through r20; it did not vote for r22--r23 because their text was not in
its packet. Astra accepted $\cdec{r22}$. Round~2 gave the seats the frozen r22
text and the r22 and r23 audits. It asked whether $\cdec{r22}$ uses (38), the
public-row sampler (33)/(34) or the point-order bound (31)--(32a) as an
unproved input. All three seats found that it does not: those inputs
enter only the separate conditional program of
Section~\ref{sec:conditional}. All three found the r22 size gate sound,
and all three voted $\cdec{r22}$. Fable withdrew its remaining dissent,
finding that the rung is independent of (38). The seats voted under RH,
Dirichlet GRH, the corrected KeyBreak estimates and the short-probe
premise of r09. In this paper the first three are premises
\ref{A:grh}--\ref{A:kb}; the short-probe premise is the use of the
supporting theorem \ref{A:ct}, and the supporting result \ref{A:younis} is
a theorem under \ref{A:grh}.

\paragraph{What the resolution does not cover.} All of this review is by
AI systems. The two audits import KeyBreak's corrected estimates G.9,
G.37 and G.38; they do not derive them again. As a next step, one seat
suggests an explicit input threshold for the monotonicity step that feeds
the capped r20 call; it did not rate this step a gap. Estimate (6) and
the Carbon red-team report are unchanged (Section~\ref{sec:r08}).

The Carbon referee run made one more finding that we adopt: the probe
multiplication argument of r04 has an exposition gap as written
(Section~\ref{sec:fast}).

\subsection{Organization}
Section~\ref{sec:model} fixes the model of computation.
Section~\ref{sec:premises} states the premises.
Section~\ref{sec:main} states the theorems. Section~\ref{sec:algorithm}
describes the algorithm. Sections~\ref{sec:proofI}--\ref{sec:r09} give the
proof, in the order of the frozen round-09 supplement. Sections
\ref{sec:r10}--\ref{sec:r23} treat later rounds, one section each, and
Section~\ref{sec:r41r44} treats r41--r44.
Section~\ref{sec:barriers} discusses barriers,
Section~\ref{sec:designlimits} the limits of this design,
Section~\ref{sec:conditional} the conditional route below $1.923$ and the
refutation of its hypothesis, Section~\ref{sec:risks} the risks, and
Section~\ref{sec:record} the verification record.

\section{Model of computation and conventions}\label{sec:model}

\paragraph{Machine.} We use a multitape Turing machine with a finite
number of work tapes, a read-only input tape holding $N$ in binary, and a
read-only, one-way random tape of independent fair bits. The cost of a
run is its number of steps. We call this the \emph{bit cost}. For a fixed
input $N$ the cost is a random variable of the tape; \emph{expected cost}
means its expectation over the tape, with $N$ fixed. No average over inputs
is taken.

\paragraph{Guarantees.} An algorithm \emph{completely factors} $N$ if
every output it produces is the list of primes dividing $N$, with
multiplicities, each verified by a deterministic primality test. We
require output correctness on every tape and termination on every tape.
Termination on every tape implies termination with probability one.

\paragraph{Asymptotic statement.} ``Expected bit cost
$L_N[1/3,c+o(1)]$'' means: there is a function $\eps(N)\to0$ such that
for every $N\ge2$ the expected cost is at most $\exp((c+\eps(N))\Lam(N))$.
Nothing is asserted about $\eps$ beyond its limit; in particular no
effective input threshold is known (Section~\ref{sec:crossover}).

\paragraph{Tape costs of basic operations.} On tapes, addition and
comparison of $s$-bit integers cost $O(s)$; schoolbook multiplication and
division cost $O(s^2)$; sorting $k$ records of $\ell$ bits by merge sort
costs $O(k\ell\log k)$. Integer multiplication by the multitape algorithm
of Sch\"onhage and Strassen costs $O(s\log s\log\log s)$ \cite{ss71};
Section~\ref{sec:fast} uses it. Every factor that is polynomial in $n=\bit(N)$ is
$\exp(o(\Lam))$, and we absorb it.

\paragraph{Implementation of round r44.}
Appendix~\ref{app:multitape} gives the tape layouts, prices the
searches and sparse solve, and counts each transition of a timed
subprogram. For each r44 ledger row, the tape implementation
satisfies the stated upper-bound coefficient.

\paragraph{The ledger.} A fixed program has a fixed finite list of
operation classes (rows), independent of $N$. If row $i$ costs at most
$\exp((c_i+o(1))\Lam)$ in expectation, the total is
$\exp((\max_i c_i+o(1))\Lam)$. The coefficient of a program is therefore
the largest row. Programs with $2^{44}$ or $2^{54}$ bands still have a
fixed number of rows; the number is fixed before $N\to\infty$.
Each row includes failed attempts.

\paragraph{Notation.} Put $n=\bit(N)$ with $\bit(x)=1+\lfloor\log_2x\rfloor$,
$m_b=\bit(n)$, $D=\log N/\log\log N$. The degree $d$ is an odd integer
with $d\sim\kappa D^{1/3}$, $M=\lfloor N^{1/d}\rfloor$, and the factor base
bound is $B=2^{e_B}$ with $\log B\sim b\Lam$. Thus $\kappa$ and $b$ are
the two main parameters. Cutoffs are $Y_i=2^{e_i}$, search widths
$V_i$; exponents of widths in units of $\log M$ are written $v,H,\dots$
For $t_X=\sqrt{\log X\log\log X}$, the classical estimate
$-\log\rho(u)\sim u\log u$ converts smoothness probabilities into
$\Lam$-units: a number of size $M^{h+o(1)}$ is $B$-smooth with probability
$\exp(-(h/(3\kappa b)+o(1))\Lam)$, and a number of size $B^{dg}$ with
probability $\exp(-(\kappa g/3+o(1))\Lam)$.

\paragraph{Equation numbers.} Parenthesised equation numbers follow the
numbering of the frozen supplements, which agrees across them. Numbers
above (12), for example (14), (23)--(28), (30), (111)--(112), (116) and
(120)--(122), refer to the frozen cumulative supplement
\texttt{supplement-r44.tex} \cite{Sr}, not to this paper; only a few of
them, such as (29), (38) and (71$'$), are also displayed here. Section numbers
written \S$n$ inside a citation of a supplement refer to that supplement.

\paragraph{Review vocabulary.} In proof sections, ``\PROVED'' means the
cited supplement marks the step PROVED or ROUTINE and the independent audit
of that round agreed. ``\GAP'' means the supplement, its checker, its audit
or a committee seat records an open step. We never upgrade a \GAP.

\section{Premises}\label{sec:premises}
The main theorem has three number-theoretic premises: RH and GRH for Dirichlet
$L$-functions (premise \ref{A:grh}) and the corrected KeyBreak estimates,
including the guard-(29) change (premise \ref{A:kb}). The proof also uses
two supporting theorems, which are not premises: the zero-free strip
claimed unconditionally by Cureton and Thorner (unrefereed preprint) (\ref{A:ct}) and Younis's theorem,
which holds under RH (\ref{A:younis}).

\begin{assumption}[RH and Dirichlet GRH]\label{A:grh}
The Riemann hypothesis, and the Riemann hypothesis for every primitive
Dirichlet $L$-function.
\end{assumption}
We assume both statements and cite the pinned Lean project separately
\cite{grhlean}. The running-time deduction from them is a paper proof.

\begin{assumption}[corrected KeyBreak estimates]\label{A:kb}
The analytic and algorithmic estimates of \cite{kb} that we cite by their
numbers (G.2--G.55, H.1--H.32, E.1--E.27), with three errata: in G.3 the
conditional progression estimates refer to admissible root residues; in
G.6 the per-point progression mass includes its spacing, and the last
equality of (G.27) is an upper bound; H.2's half-acceptance claim requires
a nonempty box. From round r19 (right witness) on, H.1 and the affected
G-lemmas are used in a changed form: H.1 with the guard
$\sigma\ge2^{20A^2t_d}Y_1^2Y_2$ of (29) in place of KeyBreak's $Y_1^3$,
and $\epsilon=1/512$ in (G.17).
\end{assumption}
This change re-enters KeyBreak's proofs at pp.~109, 123 and 126; it is not a
use of the statements as published. The audit \texttt{rb-guard29}
\cite{guardaudit} re-checks those three places and rates the change SAFE.
A second audit against KeyBreak pp.~104--130 (\texttt{rb-guard29-recheck}) lists every conditioning case: at the top level the child may exceed $Y_2$ but supplies the only coefficient equation; an internal pair shares one child $q\le Y_2$ and exposes at most one parent $\ell\le Y_1$ each; it rates the guard SAFE \cite{guardrecheck}.
\cite{kb} is unrefereed. Our committee found its conditional bound
established with these errata, three seats of three, at paper level
\cite{kbverdict}. The schedule constants were checked for arithmetic but
not each against the manuscript.

\begin{support}[Cureton--Thorner zero-free strip, claimed unconditionally]\label{A:ct}
For every number field $F$, $\zeta_F(s)\ne0$ for $\Re s>31/32$, $s\ne1$.
The short probes of r05--r09 use it (Section~\ref{sec:shortprobes}).
\end{support}
This is the theorem of Cureton and Thorner \cite{ct}. Their Theorem~1.1
reads: ``If $K$ is any number field, then $\zeta_K(s)\ne0$ when
$\Re s>31/32$ and $s\ne1$'' \cite[p.~3]{ct}. Their abstract states that
the result was proved and formalized in Lean using AxiomProver. The
result is claimed unconditionally. The preprint is an unrefereed report
whose result was proved and formalized with an AI prover (AxiomProver). Our Lean replay of its formal
proof (\cite{ctlean}) compiled all 5,510 modules offline; stock checks on two
machines accepted 5,509 distinct modules, including both endpoints, and
Lean's kernel accepted the remaining one, which exceeds the stock checker's
memory even at 219~GiB; both endpoints
use only the standard axioms \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound}, and a planted false variant was rejected
\cite{replaydzzf}. Lean compared the formal statement with this one: for
each number field $F$, $\zeta_F$ continues and is nonzero for
$\Re s>31/32$, $s\ne1$. Our audits found its use sound \cite{probeaudit}.
The audits and the committee call its use the r09 short-probe premise. It
enters only the short-probe argument.

\begin{support}[Younis]\label{A:younis}
Theorem~1.3 of \cite{younis} (under RH; uniform for $w^\theta\le h\le w$,
$(\log w)^K\le y\le2w$ at fixed $\theta>1/2$), and, for bound (7), Lemma~2.3
of \cite{younis} under RH together with equation (2.5) in the proof of its
Lemma~2.4. Its \S7.1 supplies the range extension of Lemma~2.4 used by the
alternative integrated route of the frozen r08 proof.
\end{support}
The supporting result \ref{A:younis} is a theorem under \ref{A:grh}. We
list it separately because its transfer to half-Hasse windows,
estimate~(6), is new in this work and is the main risk.

\paragraph{Inputs from our earlier papers.} Every round also uses
results of our own two earlier papers: the staged private arrival counts
and divisor covers of \cite{R} (staged private shapes, coefficient
$2.510$) and of its supplement \cite{B} (two top search widths, $2.495$).
Both are AI-audited, not refereed, and published in this repository
(\texttt{paper/}).

\paragraph{Classical inputs.} Lenstra's analysis of the elliptic-curve
method and Deuring's count of curves with given trace \cite{len87};
a lower bound $L(1,\chi)\gg1/\log\log|D|$ under Dirichlet GRH;
the effective Chebotarev theorem of Lagarias and Odlyzko, Theorem~1.3,
which is unconditional \cite{lo}; the Canfield--Erd\H{o}s--Pomerance
estimate \cite{cep}; Wiedemann's method \cite{wied}.

\begin{table}[t]
\centering\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}p{4.2cm}p{4.0cm}p{6.6cm}@{}}
\toprule
Input & Source & Where used\\
\midrule
RH and Dirichlet GRH & \cite{grhlean} (Lean) & throughout via \cite{kb}; (6); $L(1,\chi)$ bound\\
Relation counts, concentration, incidence transfer (G.2--G.55) & \cite{kb}, corrected & every descent level; good-prime supply\\
Genus-two test H.3, field law H.1, G.20 & \cite{kb} & public recognition; marked-point count (r09)\\
Private root fibre E.5; certificates H.6--H.32 & \cite{kb}, \cite{kn} & final gcd; probes; recursion\\
Uniform zero-free strip $31/32$, claimed unconditionally & \cite{ct}, unrefereed preprint & short probes (r05 on)\\
Effective Chebotarev, Thm.~1.3 & \cite{lo} & probe supply\\
Smooth numbers in short intervals & \cite{younis} & long-window step of (6)\\
Estimate (6): smooth orders in $(p+2,p+\sqrt p/2)$ for almost all $p$ & \textbf{new} (r08) & private ECM (r08 on), public top (r09 on)\\
Exceptional reciprocal sum (8) & \textbf{new} (r09) & public top ECM\\
Curve count per trace, ECM split & \cite{len87}, Deuring & private and public ECM\\
Quantified diagonal $5/\mu$ & \textbf{new} (r06) & terminal mean\\
Staged admissions, divisor cover & \cite{R,B} & arrival counts, all rounds\\
Rational-prime transfer between fields & \textbf{new} (r11--r14) & later rounds only\\
Small-divisor race (bounded H.3 split) & \textbf{new} (r16), on \cite{kb,R} & r16 on\\
Same-field bad-mass recurrence, $\nu\le119$ & \textbf{new} (r18) & r18 on; audit \cite{recaudit}, SOUND\\
Local root-modulus guard (29) & \textbf{new} (r19), changes H.1 & r19 (right witness) to r44; audit \cite{guardaudit}, SAFE\\
Size-gated recursive residual call & \textbf{new} (r21), on \cite[\S5.1]{kb} & r21 on\\
Recovery branch, sequential coordinates, rectangular lattice, two timers & \textbf{new} (r41--r44) & r41 on; audits \cite{audit4144}\\
Multitape fast multiplication & \cite{ss71} & probe arithmetic (r04)\\
\bottomrule
\end{tabular}
\caption{Load-bearing inputs. ``New'' means proved in the supplements of
this work and reviewed by AI only.}
\label{tab:inputs}
\end{table}

\section{Main results}\label{sec:main}

\begin{theorem}\label{thm:main}
Assume RH, Dirichlet GRH and the corrected KeyBreak estimates
(premises \ref{A:grh}--\ref{A:kb}). The proof also uses the supporting theorems
\ref{A:ct}, which is claimed unconditionally by Cureton and Thorner (unrefereed preprint), and \ref{A:younis}, which follows from
\ref{A:grh}. (The proof uses estimate (6) of Section~\ref{sec:r08}, proved twice: Section~\ref{sec:six} and Appendix~\ref{app:six}; see Section~\ref{sec:statuswork}.) Apart from the exclusion at $1.9431365$ for r44's own shared-base two-timer model, no proven model barrier covers the devices of rounds r41--r44; the older barrier scripts do not model them (Section~\ref{sec:designlimits}). There is a randomized multitape Turing
machine $\mathcal A$ with the following properties for every integer
$N\ge2$.
\begin{enumerate}
\item On every random tape, $\mathcal A$ halts, and its output is the
complete prime factorization of $N$ with multiplicities.
\item The expected bit cost of $\mathcal A$ on input $N$, over its random
tape, is at most $\exp\bigl((\cBest+o(1))\Lam(N)\bigr)$ as $N\to\infty$,
where $\cBest=\cBestExact$.\footnote{The Fable seat's internal panels split 2--1; the dissenting panel's condition, an independent recompute of the r44 margins in a fresh arithmetic stack, was then met (\texttt{rb-r44-recompute}: R44-CONFIRMED) \cite{r44recompute}. Earlier rounds give larger coefficients: \earlierRungs. They are stated in
Theorem~\ref{thm:later} with their status. The conditional value of
Section~\ref{sec:conditional} is not part of any theorem in this paper.}
\end{enumerate}
\end{theorem}

The proof of Theorem~\ref{thm:main} is the proof of round \cBestRound.
Sections~\ref{sec:proofI}--\ref{sec:r09} give the descent of rounds 03--09,
and Sections~\ref{sec:r11}--\ref{sec:\cBestRound} give the changes up to
\cBestRound. The full text is \csource{\cBestRound}; the supplement is
cumulative. In the r44 program the rational entry and all $38$ auxiliary
ideal searches tie at the coefficient, and both residual coordinates are
factored by timed calls of the fixed r42 program, which in turn calls the
r22 program, which calls the r20 program. The steps below $1.998$ also rest on the audits
\cite{recaudit,guardaudit} of Section~\ref{sec:lowerrungs}.
Theorem~\ref{thm:mtr44} implements the fixed r44 witness and its
timed subprograms in the machine model of Section~\ref{sec:model}.

\begin{theorem}[fixed programs by round; claimed, status per round]\label{thm:later}
For each round r03--r44 in Table~\ref{tab:history} that lists a
coefficient, the corresponding section below and its supplement claim that,
under the same number-theoretic premises and, for every round
other than r44 and the rounds it calls (r42, r22 and r20), which
Appendix~\ref{app:multitape} covers, the multitape refinement of
Section~\ref{sec:model}: an implementation of that round's program
on the machine of Section~\ref{sec:model} within its ledger costs
(for rounds from r08 onward, the proof uses estimate (6), proved in Section~\ref{sec:six} and Appendix~\ref{app:six}; see Section~\ref{sec:statuswork}), a fixed program with the properties of
Theorem~\ref{thm:main}(1) has expected bit cost at most
$\exp((c+o(1))\Lam)$ with the $c$ of that row. Each claim carries exactly
the review status of its row and no more. Theorem~\ref{thm:main} is the
case r44. Rounds r19 (right witness) to r44 depend on guard (29), which
the audit \cite{guardaudit} rates SAFE.
\end{theorem}

\begin{proposition}[model-relative infima]\label{prop:infima}
Within the cost accounting specified in each round, the infimum of the
charged coefficients is: in $(2.248355020065372,\,2.248355020065373)$ for
the r06 accounting; in $(2.154630215299,\,2.154630215300)$ for the r09
accounting; an algebraic number of degree $75$ in
$(2.0178957354818037516397500336,\,2.0178957354818037516397500337)$ for the
r12 chain; $c_\star\in(1.996390458118005,\,1.996390458118006)$ for the
r14 family (r15); the root of (27) in
$(1.955393695276215,\,1.955393695276216)$ for successive bridges (r17);
and the root $c_*$ of (30) in $(1.946427657089792,\,1.946427657089793)$
for one auxiliary bank with guard (29) (r19). In each case one program
with timed, verified restarts attains the infimum as an upper
coefficient. The last three carry the status of their rounds.
\end{proposition}
These are lower bounds on specified charges inside an upper-bound proof.
They are not lower bounds for factoring.

\begin{proposition}[terminal-step barrier]\label{prop:barrier}
In the terminal-step accounting of Sections~\ref{sec:r06}
and~\ref{sec:r12}--\ref{sec:r15}, every feasible budget satisfies
$c\ge(64/9)^{1/3}$.
\end{proposition}
The proof is in Section~\ref{sec:barriers}.

\section{The algorithm}\label{sec:algorithm}

\subsection{KeyBreak's skeleton}
We describe the source algorithm in our own words; \cite[\S2 and
App.~F.9]{kb} is authoritative.

\emph{Preprocessing.} Remove factors below $B$ by trial division; test
for primes and prime powers. A continuing input is odd, $B$-rough and not
a prime power.

\emph{Field.} Draw a prime $Q\in(3M/4,M]$ and an integer
$r_0\in(M/2,3M/4]$, giving the rational form $G(X,Y)=QX-r_0Y$. Draw a
homogeneous form $F$ of degree $d$ with $F(r_0,Q)=N\cdot(\text{odd})$ from
the finite Gaussian law H.1. Both forms vanish at the same point modulo
$N$, which links the rational and algebraic sides.

\emph{Private rows.} For each row draw a private root $h\bmod N$ and
release only $R=h^2\bmod N$. Lattice reduction gives a short pair $(u,v)$
with $u\equiv Rv\pmod N$. The two \emph{private coordinates} $u,v$ must
factor into prescribed numbers of primes in prescribed bands (the private
\emph{shape}). Each such prime is a \emph{top request}.

\emph{Descent.} A request is a prime (or a prime ideal of degree one) at
some level $i$. It is eliminated by a primitive point $(a,b)$ in a box of
width $V_i$ on the special-prime lattice, with $|G(a,b)|$ $B$-smooth and
$|F(a,b)|/\ell$ smooth at the next cutoff $Y_{i+1}<\ell$. The new prime
ideals of odd valuation become requests at the next level. A tree is
complete when all leaves are in the factor base. A row is kept only if
all its trees complete.

\emph{Square.} Quadratic characters from \emph{probes} (degree-one prime
ideals of larger norm, chosen before relation collection) certify that
a product of rows is a square in the number field. Linear algebra over
$\F_2$ gives a dependency. An integral square root $Y$ is computed and
verified. The product $X$ of the private roots of the chosen rows gives
$\gcd(X-Y,N)$, which is proper with probability at least $1/2$ because the
public transcript is independent of the choice of each square root (E.5).

\emph{Recursion and termination.} Any proper divisor found anywhere is
verified and returned at once; the algorithm recurses on the factors.
A persistent trial divisor advances in every failed epoch, which gives
termination on every tape. Epochs that exceed their budget restart with
fresh coins.

\subsection{Changes made in this line}
\begin{itemize}
\item \emph{Staged screening} \cite{R}: the two private coordinates are
screened band by band, from the smallest band upward; a coordinate that
fails a band is discarded, and only completed shapes launch descents.
\item \emph{Cutoff rule} (r03): $E=e_i-e_B>0$, $e_{i+1}=e_B+\lfloor rE\rfloor$,
$V_i=2^{\lceil g e_B+sE\rceil}$, until $e_j=e_B$.
\item \emph{Signs} (r03): retained character values are binary Jacobi
symbols, which agree with Euler's criterion at true prime probes.
\item \emph{Probes} (r05): length $S^*=128(T^*)^3$, polynomial in $n$.
\item \emph{Paths} (r05): band $h$ carries its own first child cutoff
$x_h=q_0v_h$ and the same internal recurrence down to the common base.
\item \emph{Terminal mean} (r06): a smaller terminal box, justified by
the quantified diagonal.
\item \emph{Private recognizer} (r08): Lenstra's ECM with a capped scalar
and a capped trial count; the public descent keeps H.3.
\item \emph{Public top} (r09): ECM above $U=2^{\lceil\sqrt d\rceil e_B}$,
H.3 below; scalar-projection Wiedemann on a sparse matrix.
\end{itemize}

\subsection{The algorithm on one page}\label{sec:onepage}
\noindent\fbox{\parbox{\dimexpr\linewidth-2\fboxsep-2\fboxrule}{\small
\textbf{Algorithm T3} (fixed program with parameters
$\kappa,b,g,r,s,q_0,m,T,(w_h),(A_h),l,t',\xi$ chosen before $N$).
Input $N\ge2$.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item Trial division to $B$ (to $B_R$ from r11 on); primality and
prime-power tests; return if finished. Keep a persistent trial divisor
above $B$ and advance it once per failed epoch.
\item \textbf{Epoch.} Draw $(Q,r_0)$ and $F$ by H.1; run the acceptance
guards; exit with any proper gcd.
\item Draw short probes (degree-one ideals of norm about $2^{S^*}$,
$S^*=128(T^*)^3$) and certify them.
\item \textbf{Rows.} Repeat up to the attempt cap: draw a private root
$h$, set $R=h^2\bmod N$, reduce to $(u,v)$. For $h=1,\dots,m$ screen both
coordinates for $k_h$ primes in band $h$ with ECM (scalar exponent $l$,
trial exponent $t'$, in units of $t_X$); stop the attempt at the first
failed band. On a complete shape, descend each private prime: at the top
use box $V(v_h)$, then the excess-contracting levels to $B$. Recognize
public cofactors by ECM above $U$ and by H.3 below. Keep the row if
every tree completes.
\item When $C+1$ rows are kept, compute Jacobi sign columns, register
columns by sorting, and find a dependency by scalar-projection Wiedemann.
\item Form the product, compute and verify the integral square root $Y$,
multiply the private roots to get $X$, and test $\gcd(X-Y,N)$.
\item Return verified factors and recurse. On any cap overflow, end the
epoch and restart with fresh coins.
\end{enumerate}
From r11 on, step 4 also cancels each incoming old ideal at its first
active level and transfers the remaining rational prime through a bank
of independent auxiliary fields (Sections~\ref{sec:r11}--\ref{sec:r15}).
From r16 on a bounded H.3 split races the descent; from r18 on one
auxiliary bank with a same-field ideal descent replaces the rational
banks; from r21 on the residual private coordinates are factored by
timed calls to the r20 program (Sections~\ref{sec:r16}--\ref{sec:r23});
from r41 on both residual coordinates are factored by timed calls of the
fixed r22 or r42 program (Section~\ref{sec:r41r44}).}}

\subsection{The cost rows}\label{sec:rows}
For the r08 and r09 programs the rows are: trial division and field setup
($b$); admission of complete trees ($b+\xi$); private screen at stage $h$
($b+\xi+S_h/3+\tau w_h$ with $S_h=\sum_{j\ge h}A_j$, $\tau=l+t'$);
private shape draws; raw draws and recognition at near, far and top
public requests; short-probe construction ($0$); retained signs ($b$, with
an allowance of $2b$ for expanded operands); one sparse registration or
sort ($b$); matrix assembly ($2b$); dependence ($5b/2$ dense, $2b$ sparse in
r09); products and the verified integral root ($(1+\log_23)b\le2.59b$,
and $35b/17$ in r09). The ledgers in the supplements list every row with
exact rationals and outward enclosures of radicals.

\section{Proof, part I: rounds 03--04}\label{sec:proofI}
This part follows \S\S1--6 of the frozen supplements
\texttt{supplement-c7\_3-and-913\_400.tex} and
\texttt{supplement-c2.15463.tex} \cite{S03,S09}.

\subsection{What the common-cutoff ledger can certify}\label{sec:oldledger}
\PROVED\ Consider the accounting of T1/T2: a last active internal step with
child cutoff $B$, both Dickman losses charged, G.38 certified by the G.13
separate-period estimate with $\eps_G=1/32$, and the schoolbook H.27
evaluation row $b+2\kappa$. The period estimate needs a value endpoint of
at least $M^{11/5-o(1)}$; the two smoothness losses then charge
$16/(15\kappa b)$. Hence
\[
 c\ \ge\ b+\max\{2\kappa,\,16/(15\kappa b)\}\ \ge\ b+2\sqrt{8/(15b)}
 \ \ge\ 3(8/15)^{1/3}=2.4328\ldots,
\]
by AM--GM. The infimum is attained in the limit by a family of fixed
programs. Any fixed $0<\eps_G<1/4$ still gives the weaker floor
$3(1/2)^{1/3}=2.3811\ldots$. The coefficient $7/3$ beats both because
r03 removes the schoolbook evaluation row. Global optimality for the
Jacobi variant is a \GAP; the $7/3$ bound does not use it.

\subsection{Finite schedules and the excess-contracting cutoff}
\PROVED\ Take the least odd $d\ge3$ with $d^3m_b\ge\kappa^3n$, $t=dm_b$,
$e_B=\lceil bt/\kappa\rceil$. At every active level put $E=e_i-e_B>0$,
$e_{i+1}=e_B+\lfloor rE\rfloor$, $V_i=2^{\lceil ge_B+sE\rceil}$. Every
positive excess decreases, a step with excess one is allowed, and after
$h$ steps the excess lies within $1/(1-r)$ of $r^h(e_1-e_B)$, so the
depth is $\Theta(\log D)$. The guards
$2\log_2V_i-e_i\ge(2g-1)e_B+(2s-1)E$ and
$\log_2V_i-e_{i+1}\ge(g-1)e_B+(s-r)E$ show that boxes exceed twice the
base, exceed the child cutoff by a factor $33$, and cover their own parent.
The r03 witness uses $(\kappa,b)=(.875,.865)$, $g=1.36$, $r=.17$, $s=.51$
and $512$ private bands at three top widths.

\subsection{Uniform densities on the new levels}
\PROVED\ With $X_i=16(n+2)^{12}\sigma MV_i^d$ the G.25 reference, the
ratio $\log_2(2X_i)/(de_{i+1})$ is $(H_be_B+sE+o(t))/(e_B+rE+O(1))$ with
$H_b=g+(1+2v_H)/(b\kappa^2)$. It is bounded uniformly, and on
$E>\lfloor\sqrt d\rfloor e_B$ it is at most $s/r+o(1)$. A
depth-dependent split into near and far ranges at
$E=\lfloor\sqrt d\rfloor e_B$ then gives smoothness and density bounds
with uniform $o(1)$ remainders at every depth, including the last step.

\subsection{Admission, Jacobi signs and the 7/3 ledger}
\PROVED\ Private masses $\alpha_h$ with $\sum\alpha_hz_h=1$ and the staged
harvest of \cite{R} give stage-$h$ arrival coefficient at most
$b+\eps+\kappa\sum_{l\ge h}\alpha_l/3$, failed attempts included. The
same good-prime product set lower-bounds the supply for both coordinates,
and a larger set (the full bands) bounds the arrivals.

The only change in H.6--H.27 is the sign: return the Jacobi symbol
$\bigl(\tfrac{a'-b'u}{p'}\bigr)$, rejecting on zero. At a true prime probe it
is the Legendre symbol, so the matrix on every successful probe table is
unchanged; a composite table entry is already a first-error event of H.25.
The binary algorithm (shifts, swaps by reciprocity, subtractions) uses
$O(S)$ steps of cost $O(S)$ on tapes, for $S=\bit(p')$. With the original
probe length $\log S^*=(2\kappa/3+o(1))\Lam$ the retained-sign row is
$b+4\kappa/3$.

The r03 witness then has probe construction $8\kappa/3=7/3$ as its largest
row. The largest private row is
$364796287830651971/156372524010000000=2.33287\ldots$. The verified square,
E.5 and the persistent trial divisor give the expectation and termination.

\statusline{r03}

\subsection{Faster arithmetic in probe proposals (round 04)}\label{sec:fast}
\PROVED\ Keep the probe proposal law; change only the arithmetic.
Multiply integers by the multitape algorithm of Sch\"onhage and Strassen,
in $O(s\log s\log\log s)\le O(s^{18/17})$ steps on tapes \cite{ss71}.
Reduction modulo a proposal $p$ uses one precomputed reciprocal
$\lfloor2^{2s}/p\rfloor$ and one conditional subtraction. This gives
$913/400$, with the retained Jacobi signs as the largest row.

\GAP\ (exposition, frozen text). The frozen r04 supplement
\cite[\S5]{S03} proves the multiplication bound with a Toom--Cook product
at $Q_0=2^{17}$ limbs, evaluated at $0,\dots,2Q_0-2$. As written, that
argument does not bound the denominators of the inverse Vandermonde
matrix, and it speaks of one-bit division remainders. (For nodes
$0,\dots,m$ each Lagrange denominator divides $m!$.) The Carbon referee
run found this \cite{carbonreview}. The denominator is a constant of the fixed machine,
so the bound is not in doubt, but the text does not prove it. We replace
that argument by the citation above. The frozen file is unchanged.
Sch\"onhage--Strassen multiplication also gives the products-and-root row
of r09 and later an exponent of $2b$ in place of $35b/17$, which is no
worse. We keep the frozen charges, so no coefficient in this paper
changes.

\GAP\ (committee, one seat of three). The committee seat Fable found that
with schoolbook reduction of an expanded sign operand the sign row becomes
$2b+2\kappa/3\approx2.327>913/400$. The round-07 supplement adds a block
reduction for expanded operands; that repair was audited with r07 but
has not been re-reviewed by the committee. From r05 on the short probes
make this row irrelevant.

\statusline{r04}

\subsection{The Jacobi-ledger floor}
\PROVED\ For the r04 accounting, with any finite private grid and all top
widths free, the infimum of the charged coefficient lies in
$[4563/2000,913/400]$, an interval of length $1/1000$
\cite[\S6]{S09}.

\section{Proof, part II: rounds 05--07}\label{sec:proofII}
This part follows \S\S7--11 of \cite{S09}; the original texts are
\cite{S05,S06,S07}.

\subsection{One descent cutoff per private band (round 05)}\label{sec:r05}
\PROVED\ Use $m$ equally spaced private grid points $w_h=ht_0/m$,
$z_h=3\kappa w_h^2/2$, top width exponent $v_h=(1/2+1/(100m))z_h$,
and first child cutoff exponent $x_h=q_0v_h$ with $q_0=31/50$. Every
path keeps its band index down to the common base, with the same
$g,r,s,e_B$; the index selects a search and never enters a parity
column. The field guards $\max(v_h,x_h,z_{h-1})<fz_h<z_h<2v_h$ hold with
$f=1-1/(2m)$, and each private parent exceeds its own top denominator
and child cutoff, so the distinguished primes are recovered uniquely in
every cell. With
\[
 \phi(T)=\frac2{9T^2}+\frac43T,\qquad
 I_m(T,\xi)=\phi(T)+\frac Tm-\frac T{3m^2}+\xi(1+T),
\]
the short-probe witness has $m=2^{28}$, $\kappa=1.317082313337$,
$t_0=.580058414489$, $g=1.3911149621$, $\xi=10^{-13}$ and
$b=c-I_m(t_0,\xi)$. The last private screen sets $c=\cexact{r05}$.

\subsection{Short probes}\label{sec:shortprobes}
\PROVED\ For a nontrivial class $[\gamma]$ of $H_{D_f}$ put
$L'=K(\sqrt\gamma)$, of degree $2d$ with discriminant bounded by E.2. Set
$S^*=128(T^*)^3$ and $X=2^{S^*}$, with $T^*$ the integer bound of H.22.
Then, at $z=X/2,X$,
\[
 \frac{\log z}{n_{L'}(\log|\Delta_{L'}|)^2}\ \to\ \infty .
\]
The displayed ratio tends to infinity, so the Lagarias--Odlyzko threshold
holds for sufficiently large $N$. Lagarias--Odlyzko Theorem~1.3, with any exceptional zero bounded by
$31/32$ by \ref{A:ct}, gives $(1/4+o(1))X/\log X$ inert primes in
$(X/2,X]$. At least $X/(10\log X)$ degree-one ideals detect the class.
H.22--H.25's caps and union bounds go through with $S^*$ polynomial in
$n$, so probe construction has coefficient $0$ and retained signs $b$.
The short-probe argument adds no Dedekind GRH hypothesis; the Dirichlet
hypothesis is used elsewhere in the descent \cite{probeaudit}.

\subsection{Sharp infimum with band-dependent cutoffs}
\PROVED\ For the r05 private-stage and terminal-mean accounting the
infimum is $2.2531831856\ldots$ \cite[\S8]{S09}.

\subsection{A smaller terminal mean (round 06)}\label{sec:r06}
\PROVED\ In the concentration step (G.6 and Proposition G.10) it suffices
that the mean count satisfies $\mu\ge D^{6A}$, $A=(j+10)^3$. The key
inequality is a quantified diagonal. For the evaluated tests $0\le f_P\le1$
with means $a_P$, and retained proxies $d_P\ge0$ with $\|d_P\|_2\le2a_P$,
\[
 \sum_P\E(f_P-d_P)^2\ \le\ \sum_P(a_P+4a_P^2)\ \le\ 5\mu,
 \qquad \mu=\sum_Pa_P,
\]
so the diagonal costs at most $5/\mu$ in the normalized second moment.
The hypothesis $d_P\ge0$ holds in the application, where $d_P$ is a density
proxy. For signed $d_P$, Cauchy--Schwarz gives $9a_P$ in place of
$a_P+4a_P^2$, which does not affect $\mu\ge D^{6A}$.
The distinct pairs are handled as in G.37 and G.9. A smaller terminal box
therefore suffices all the way to extraction. The program with $2^{35}$
bands has $c=\cexact{r06}$; a $1024$-band program gives
$1877803133208461/834977280000000<2.249$.

\statusline{r06}

\subsection{Infimum with the revised mean condition}
\PROVED\ For the r06 charges the infimum lies strictly between
$2.248355020065372$ and $2.248355020065373$, and one program with timed,
verified restarts attains it as an upper coefficient \cite[\S10]{S09}.

\subsection{The optimal finite private grid (round 07)}\label{sec:r07}
\PROVED\ Fix $m$ and a grid $0=w_0<\dots<w_m=T$ with masses $A_i$ and
suffix sums $S_i$. Summation by parts gives $1=\tfrac32\sum_i
(w_i^2-w_{i-1}^2)S_i$ and the stage charges give $S_i\le3(u-2w_i)$ with
$u=c-b$. Hence
\[
 u\ \ge\ \frac2{9T^2}+\frac2{T^2}\sum_iw_i(w_i^2-w_{i-1}^2).
\]
With $V_m$ the minimum of the sum at $T=1$, $V_1=1$ and
$V_m=1-4/(27V_{m-1}^2)$, decreasing to $2/3$. In the r06 cost model,
$160$ bands are necessary and sufficient to go below $2.250$ and $409$ to
go below $2.249$. The program with $2^{54}$ bands has $c=\cexact{r07}$.
Section~5 of \cite{S07} also repairs the reduction cost of
an expanded sign operand.

\statusline{r07}

\section{Proof, part III: the elliptic private screen (round 08)}\label{sec:r08}
This section summarizes \S12 of \texttt{supplement-c2.169.tex}
\cite{S08}, which is reproduced unchanged in \cite{S09}. It completes the
proof of the r08 coefficient, the headline of earlier drafts.

\subsection{Estimate (6)}\label{sec:six}
Let $t_X=\sqrt{\log X\log\log X}$ and $y=\exp(l\,t_X)$ for a fixed rational
$l>0$; r08 uses $l=3/4$.

\begin{proposition}[estimate (6)]\label{prop:six}
Assume RH. There is a set $S$ of primes with $O(X^{5/6})$ elements in each
interval $(X,2X]$ such that every prime $p\in(X,2X]\setminus S$ has at
least
\[
 \sqrt p\,\exp\bigl(-(1/(2l)+o(1))t_X\bigr)
\]
integers $h\in(p+2,p+\sqrt p/2)$ with $h\equiv2\pmod4$ and all prime
factors at most $y$. The $o(1)$ is uniform over $p\notin S$.
\end{proposition}

\emph{Outline} \PROVED\ (\cite[\S12]{S08}; audit \cite{y6audit}).
Fix a smooth bump $\psi$ on $(1,2)$ with $0\le\psi\le1$, bounded below on $[4/3,5/3]$, and
let $A_a(x)$ be the $\psi$-weighted density of $y$-smooth $h\equiv2\bmod4$
in a logarithmic window of width $a$ at $x$, normalised as
\[
 A_a(x)=\frac1{ax}\sum_{h}\psi\Bigl(\frac{\log(h/x)}a\Bigr),
\]
the sum running over those $h$. Take $\Delta=X^{-1/4}$
(long) and $\delta=X^{-1/2}/64$ (half-Hasse).
\begin{enumerate}
\item \emph{Long window.} Count smooth multiples of $2$ and subtract
multiples of $4$ on intervals of length $\asymp X^{3/4}$. Younis's
Theorem~1.3 with $\theta=7/10$ applies to both, and gives
$\Psi(2w,y)=(2+o(1))\Psi(w,y)$ at comparable $w$. With the
Canfield--Erd\H{o}s--Pomerance estimate this gives
$A_\Delta(x)\ge r_X=\exp(-(1/(2l)+o(1))t_X)$ uniformly on $[X,3X]$.
\item \emph{High frequencies.} Let $F(s)=2^{-s}(1-2^{-s})\zeta(s,y)$ with
$\zeta(s,y)$ the Euler product over $p\le y$. On $3/5\le\Re s\le\beta=1+1/\log X$
and $X^{1/20}\le|\Im s|\le X$, Younis's Lemma~2.3 under RH (with
$\eta=1/2$), together with equation (2.5) in the proof of Lemma~2.4
\cite{younis}, bounds the logarithmic derivative of $\zeta(s,y)$ by
$\eps\log X$; integrating from $\beta$ gives
\[
 |F(v+it)|\ \ll\ (\log X)X^{\eps(\beta-v)}\ \le\ X^{1/50}. \tag{7}
\]
\item \emph{Mean square.} Write $A_\delta-A_\Delta$ by Mellin inversion on
$\Re s=\beta$, keep $|t|\le X^{1/20}$ there (error $O(X^{-3/20}\log X)$),
and move the two outer segments to $\Re s=3/5$. Plancherel in $\log x$
and $\int|K_\delta|^2+|K_\Delta|^2\ll X^{1/2}$ give
\[
 \int_X^{3X}|A_\delta(x)-A_\Delta(x)|^2\,\frac{dx}x\ \ll\ X^{-13/50}.
\]
The horizontal joins and tails are smaller.
\item \emph{To primes.} By Chebyshev the set where $A_\delta<r_X/2$ has
length $O(X^{37/50}r_X^{-2})=O(X^{5/6})$. A prime whose unit interval
$[p,p+1)$ contains no good center uses one unit of that length; for every
other prime a good center $x\in[p,p+1)$ has its window inside
$(p+2,p+\sqrt p/2)$, and the count is at least $\delta xr_X/2$.
\end{enumerate}

\paragraph{Status of estimate (6).} The supplement marks it PROVED. The
r08 audit, the r08 committee and a dedicated audit \cite{y6audit} agree,
the last with every constant tracked uniformly in $X$ and across dyadic
cells. It is a paper proof; this route has no Lean or numerical replay
of the density. The second proof (Appendix~\ref{app:six}) is checked in
Lean from RH, the Weil explicit formula and a count of zeros in unit
windows \cite{leansix}. One committee seat accepted r08 \emph{conditional on (6)}. One
red-team seat, in an interim report, classified the uniform bound (7) as
a \GAP\ pending an explicit check; after reading the dedicated audit, the
same seat considers that finding resolved \cite{r20committee}, and r17
writes (7) out as an explicit lemma.

A third red-team seat, Gemini~4 Carbon, headed its first finding FATAL
\cite{redteamcarbon}: it argued that the exponent $+1/2$ in the vertical
mean-square bound has the wrong sign, because
$\int|K_a(\sigma+it)|^2\,dt=\Theta(a^{-1})$ and not $O(a)$. The same
paragraph of that report then evaluates the integral at $a=\delta$ as
$\Theta(\delta^{-1})=\Theta(X^{+1/2})$, states that this ``matches $+1/2$
in the display'', and sums the exponents to $-0.26=-13/50<-1/5$, which is
the bound of this section. Carbon also questions the application of (7) and
checks the truncated tail. It calls the long-window citation of Younis's
Theorem~1.3 a \GAP\ repairable under RH (lines 33--40 and 176), then
says that theorem applies unconditionally in the range used (line 231). The report has no closing verdict; we keep it on
record unchanged (\texttt{review/redteam-t3/committee/carbon.md}, lines
5--14). A numerical check of this step for a smooth bump of the
admissible kind \cite{kernelscaling} fits
$\int|K_a(\sigma+it)|^2\,dt\approx2.318\,a^{-0.99996}$ over its three
smallest widths (where $a\int|K_a(\sigma+it)|^2\,dt\to2\pi\int\psi^2$) and $X^{0.4999}$ at
$\delta=X^{-1/2}/64$; a toy weight gives mean square $X^{-0.3006}$
against the predicted $X^{-3/10}$. It checks the kernel scaling and the
Plancherel normalisation, not bound (7), the contour errors or the count
of primes. The objection concerns this section's kernel shift and
bound (7); Appendix~\ref{app:six} uses neither, but it has its own
mean-square step through the explicit formula and Plancherel, with the
same kernel scaling $\int|\widehat\psi(\delta t)|^2\,dt$, so it is a
second route, not a check of this one. Other reviews also recompute the
bound of this section as written, for an explicit reason: moving the contour to $\Re s=3/5$ contributes a factor
$X^{2(3/5-1)}=X^{-4/5}$ to the mean square, which with $|F|^2\le X^{1/25}$
from (7) dominates the kernel's
$\int|K_\delta|^2=\Theta(\delta^{-1})=\Theta(X^{1/2})$; the net mean square
is at most $X^{-4/5+1/25+1/2}=X^{-13/50}$ (Appendix~\ref{app:six} gives a
second proof). This total $O(X^{-13/50})$ is recomputed by the r08 audit \cite{r08audit}, the dedicated audit of (6)
\cite{y6audit}, the r17 audit \cite{auditR} and the Opus red-team seat
\cite{redteam}. In the r20 committee round the Carbon seat cited the
dedicated audit and stated the same bound $O(X^{-13/50})$
\cite{r20committee}.
A later outside read by Gemini~4 Carbon, given only the anonymised paper,
recomputed (6) and bound (7) from first principles and found them sound
\cite{carbonoutside}; it is the same model as the red-team seat and a
committee seat, so it is not independent of either.
The r08 committee accepted (6) three of three, one seat (Fable)
conditionally \cite{r08committee}. We still list (6) as the first item
for expert review.
Appendix~\ref{app:six} gives a second proof of (6) under RH that avoids
Younis's short-interval theorem, bound (7) and the finite Euler product,
with at most $X^{1/2+o(1)}$ exceptional integer centres.

\subsection{Elliptic splits}
\PROVED\ Let $a$ be an odd composite cofactor with two distinct prime
factors after trial division to $z=2^{\lceil lk_Y\rceil}$, where $k_Y$ is
the H.3 integer for the private cutoff $Y$. Draw $A,x_0,y_0$ modulo $a$
and put $B=y_0^2-x_0^3-Ax_0$. For a useful prime $p$ of the current cell
(one outside $S$), Deuring's theorem and Dirichlet GRH give
$\gg p^{3/2}/\log^2p$ models of trace $p+1-h$ and order $h$ for each
selected $h$ from (6). Each such model contributes $h-1\asymp p$ affine
points, hence $h-1$ triples $(A,x_0,y_0)$. Multiplying the model count
by $h-1$, summing over the selected orders and dividing by $p^3$ shows
that a useful curve occurs with probability at least
$\exp(-(1/(2l)+o(1))t_X)$. Apply the odd part of the H.13 scalar. On a
useful curve $h/2$ divides the scalar, so the image of the group under
the scalar has order two: $h/2-1$ affine points go to the identity and
$h/2$ do not.
Fixing the triple at any other prime $q\mid a$ first (CRT independence),
the identity statuses at $p$ and $q$ differ with probability at least
$1/3$, and the explicit addition branches turn a difference into a
verified proper gcd. This holds with repeated prime factors.

\subsection{Price and confidence}
\PROVED\ Each unresolved node gets at most $2^{\lceil t'k_Y\rceil}L_c$
fresh trials. For a node containing a required useful prime the
exhaustion probability is at most $e^{-64L_c}$ when $t'>1/(2l)$. The
compressed factor tree has fewer than $2n$ nodes. Every node costs
$z\,2^{\lceil t'k_Y\rceil}\operatorname{poly}(n)L_c$ on every tape. So a
private screen has price $\tau w_h$ with $\tau=l+t'$; r08 uses
$\tau=3/4+17/25=1.43$. As $l$ varies, the infimum of $l+1/(2l)$ is
$\sqrt2$.

\subsection{Supply and stopping}
\PROVED\ For the lower count, intersect the good top primes of a
favourable field (three quarters of each cell) with the complement of $S$.
At least half of each cell remains, also after deleting divisors of $N$
and earlier choices, since $|S\cap(X,2X]|=O(X^{5/6})$ out of $\asymp X/\log X$.
Both coordinates are counted from the same product set. For the upper
count of arrivals, use the full bands. A missed prime matters only on
counted shapes, and those primes all lie outside $S$. Coupling along the
common history bounds the probability of any discrepancy by
$2mR_s\cdot2ne^{-64L_c}=o(1)$, with $L_c=\bit(2048Q(n+2))$ for the explicit
call count $Q\ge2mR_s$.

\subsection{The r08 ledger}
\PROVED\ Take $m=128$, $T=103/200$, $\kappa=34/25$, $\tau=1.43$ and
masses chosen so that all screens tie:
$S_h/3+\tau w_h=A_m/3+\tau T$ for every $h$. The base is
$b=261965039136407/312872140800000\approx0.83729$. The largest rows are
\[
\begin{array}{lr}
\text{private screens, stages }1\text{--}128 & 2.169000000000\\
\text{products and verified root} & 2.168583785148\\
\text{near-base raw draws} & 2.168116204844\\
\text{initial shape draws} & 2.163246484375\\
\text{top public recognition} & 2.159885890886
\end{array}
\]
(decimals rounded; exact values in \cite{S08}). All public rows, short
probes and signs, assembly, dependence and verified recovery fit. The
verified public square precedes the first private gcd, so E.5 gives a
split with probability at least $1/2$ on a favourable transcript. A
fresh epoch succeeds with absolute positive probability, which gives the
expectation; persistent trial division and verified recursion give
termination and correctness on every tape. This proves the r08
coefficient $\cexact{r08}$. \qed

\statusline{r08}

\section{Elliptic screening at the public top and a sparse kernel (round 09)}\label{sec:r09}
This section summarizes \S13 of \texttt{supplement-c2.15463.tex}
\cite{S09}.

\paragraph{Exceptional primes at the public top.} \PROVED\ Let $S_l$ be
the union of the exceptional sets of (6) over all dyadic cells. Then
\[
 \sum_{q\in S_l,\ q>U}\frac1q\ \ll_l\ U^{-1/6}. \tag{8}
\]
Take $U=2^{\lceil\sqrt d\rceil e_B}$, so $\log U/\Lam\to\infty$ and
$\log U/\log M\to0$. Mark each raw top point divisible by some
$q\in S_l$ with $U<q\le Y$, $q\nmid N$. Conditional on the rational
environment, the original coefficient law (G.20) makes each divisibility
have probability $O(1/q)$, so the expected marked count is
$O(|R|U^{-1/6})$, negligible against the top mean
$|R|\exp(-O(\Lam))$. On an unmarked smooth input every prime factor above
$U$ is useful; after those are recovered the cofactor is $U$-smooth and
H.3 at cutoff $U$ costs $\exp(o(\Lam))$. Internal public tests keep H.3.

\paragraph{Sparse dependence.} \PROVED\ The matrix has
$s_A\le h\exp(o(\Lam))$ nonzeros. A matrix--vector product costs
$(s_A+h)\operatorname{poly}(n)$ on tapes by sorting and merging. A
scalar-projection Wiedemann method, with a random right vector and
$\bit(8h)$ random row observers, finds a kernel vector of a singular
matrix of any rank with constant probability. Dependence costs $2b$.
Reducing expanded coefficients modulo $N$ by bit scans gives the
products-and-root row $35b/17$ (at most $2b$ with Sch\"onhage--Strassen
multiplication; Section~\ref{sec:fast}).

\paragraph{Fixed programs.} \PROVED\ Use $s=51/100$, $r=13/50$,
$x_h=3v_h/5$ and
\[
 I=\frac2{9T^2}+\tau T\Bigl(\frac23+\frac1{2m}-\frac1{6m^2}\Bigr),\quad
 b=c-\xi-I .
\]
The small grid ($m=512$, $\kappa=109/80$, $T=111/200$, $l=.7071$,
$t'=.7072$, $\xi=10^{-6}$) gives $431/200=2.155$. The fine grid
($m=2^{44}$, $\kappa=1.36252231180569$, $T=.554974245334589$,
$l=t'=.707106781186548$, $\xi=10^{-16}$) gives $c=\cexact{r09}$; shape
draws are second, $4.46137\times10^{-14}$ below. The infimum of the r09
charges lies in $(2.154630215299,2.154630215300)$.

\paragraph{Lean.} The finite ledger of the fine grid is checked in Lean:
every one of the $2^{44}$ private screens attains $\cexact{r09}$ exactly,
every other leading row is strictly smaller, and all positivity guards hold
\cite{leanledger}. The analytic estimates that justify the charges are
outside that theorem.

\statusline{r09}

\section{Round 10: the Gaussian scale at a change of level}\label{sec:r10}
\statusline{r10}

\paragraph{What the round shows.} \PROVED\ Fix an r09 path program with
largest top width exponent $H$. For independent centered discrete Gaussian
coefficient laws of widths $s_i\ge1$, the two-point value comparison G.19
at the top forces the geometric mean of the widths to be at least
$M^{2H-o(1)}$. On the r09 field draw, neither a field-dependent choice of
near point nor a unimodular change of the binary form removes a fixed
power of $M$ from the value or coefficient height. A fresh small field
satisfies the local Gaussian estimates.

\paragraph{What remains open.} \GAP\ Transporting an old prime ideal
into a fresh field at the listed price is not proved. A subtotal of
$56275187/28520000$ for the listed operations omits the valuation
transfer of the old ideal and is \emph{not} a factoring bound. The
factoring coefficient after r10 remains $\cexact{r09}$. Round 11 avoids
the open transfer by cancelling the ideal in the old field.

\section{Round 11: cancelling the old ideal and transferring a rational prime}\label{sec:r11}
\statusline{r11}

\paragraph{Idea.} The old field keeps each incoming good ideal $(q,u)$
through its first active level and cancels it there, by a point with
$a\equiv ub_P\bmod q$ and valuation exactly one at $q$. What remains is a
\emph{rational} correction: the old rational numerator $w=-G(P)$ may now
be smooth only at $B_R=2^{\lceil\theta e_B\rceil}$ with $\theta=8/5$.
Each prime $B<p\le B_R$ of $w$ is represented modulo $N$ by a relation
in an auxiliary field $(Q_j,r_j,F_j)$: a primitive point $P'$ with
$-G_j(P')=pu'$, $u'$ $B$-smooth, and $|F_j(P')|$ $B$-smooth. This gives
the identity
\[
 p\equiv(-Q_j/u')\,\psi_j(\xi_{P'})\pmod N,
\]
and multiplying over the old tree proves the square relation E.3 for the
same rows. No slope from the old draw is imposed on an auxiliary draw.

\paragraph{Proof points.} \PROVED\ Trial division to $B_R$ first costs
$\theta b$ and makes the input $B_R$-rough. The old rational counts at
the enlarged cutoff follow from B.26--B.29 and the G.3 cell bounds, with
two local changes at query primes and in the product convolution. A
bank of independently sampled auxiliary fields covers all required
primes on one event, and the budget covers a failed search in every field
visited. Only completed old trees need this work.

\paragraph{Ledger.} The 128-band program has largest row the old near
search, $\cexact{r11}\approx2.144178809336$. The auxiliary searches are
second at $8164847/3813000\approx2.141318384474$.

\section{Round 12: a finite chain of rational corrections}\label{sec:r12}
\statusline{r12}

\paragraph{Idea.} The rational cofactor of an auxiliary relation may
itself contain large primes, including the requested prime again. Thirty
tiers handle this: tier $j$ represents a requested prime by an atom with
$B$-smooth norm, and its rational cofactor may use primes up to the
ceiling of tier $j-1$; tier one ends at $B$. Each substitution consumes a
tier, so the recursion is finite.

\paragraph{Parameters.} $\kappa=1.2023$, $b=.82889$, $T=.59472$,
$q_0=.64$, $r=.32$, $s=.51$, $\xi=10^{-8}$, $m=65536$, and elliptic
screens with $l=.70710678$, $t'=.70710679$. With $J=c-b-2\xi$ and
$u_0=1$ the tiers are
\[
 k_j=\frac{2(1+1/u_{j-1})}{3bJ},\qquad g_j=\frac{3J}{2k_j},\qquad
 u_j=10^{-10}\Bigl\lfloor10^{10}\Bigl(2g_j-\frac{J+3\xi}b\Bigr)\Bigr\rfloor .
\]

\paragraph{Proof points.} \PROVED\ The number of occurrences grows by at
most a fixed power of $n$. The individual-prime supply estimate survives
overlapping prime ranges, at a cost polynomial in $n$.

\paragraph{Ledger and exclusion.} All auxiliary tiers tie at
$\cexact{r12}$; the private screens follow at $2.0178970798969$ and the
old near search at $2.0178959654$. For the stated chain of estimates,
every finite depth fails at budget $201789/100000$, even with free
auxiliary degrees.

\section{Round 13: the exact infimum of the correction chain}\label{sec:r13}
\statusline{r13}

\paragraph{Result.} \PROVED\ With $j=4/(9x^2)+2x/3$, $b=c-j$,
$D=2bj-x^2/2$, $A_0=9bj^2/2$, $d_0=j/b$, $Y=9D^2/(8c)$ and
$G(c,x)=(Y-1)(d_0Y-A_0)+Y$, the infimum of the r12 charges is the
$c$-coordinate of the unique solution of $G=G_x=0$ with
$.84105578<x<.84105579$. It is algebraic of degree $75$ and lies in the
interval of Proposition~\ref{prop:infima}. The proof eliminates the
variables, localizes the solution with outward radicals over $572$ closed
leaves, and uses the increasing majorant $F(u)=A_0u/(1+u)-d_0$ for the
largest reverse step from cutoff $u$.

\paragraph{Fixed program.} A 64-tier program with
$l=t'=.70710678118654752441$ has
\[ c=\cexact{r13}. \] All 64 auxiliary
raw-search budgets tie; private screens are second. A single program
with timed, verified restarts attains the infimum as an upper
coefficient.

\section{Round 14: one same-field ideal step}\label{sec:r14}
\statusline{r14}

\paragraph{Idea.} A new auxiliary field accepts a rational prime $p$ up to
$B(v)$, $v=2.58$, where $B(z)=2^{\lceil ze_B\rceil}$. Its entry point may
have prime ideals up to $B(h)$, $h=1.50$, in its norm. A second point in
the \emph{same} field clears each such ideal. Both points send their
rational cofactors to twelve lower tiers with top ceiling $B(u)$,
$u=1.604370$.

\paragraph{Parameters and predicates.} $(\kappa,b,T,\xi,m)=(1.18,.774,
.569,.0001,1024)$, $(q_0,r,s)=(.64,.32,.51)$, $l=t'=.70711$; auxiliary
degree coefficient $k=1.05$, entry box $B(2.90)$, cleanup box $B(1.55)$.
An entry point satisfies $-G(P)=pd_P$ with $d_P$ $B(u)$-smooth and
$|F(P)|$ $B(h)$-smooth; a cleanup point for an ideal $(q,s_q)$ has
$-G(P')$ $B(u)$-smooth and $|F(P')|/q$ $B$-smooth.

\paragraph{Proof points.} \PROVED\ (per supplement and audit). The
decisive area checks are
\[
 (2g_c-h)b-j_c-2\xi>.029,\qquad (2g_e-v-h)b-j_e-2\xi>.125,
\]
where the second charges \emph{both} the prescribed rational prime and the
possible ideal prime, so that entry points cannot favour ideals whose
second search fails. The population estimate at a fixed parent $p$ and a
child root has failure probability
$\eps_{p,q}\ll K^4\operatorname{poly}(n)\rho^{-1}(pq/V^2+q/M_a)$.

\paragraph{Ledger.} All twelve lower rational tiers attain $\cexact{r14}$;
the $1024$ private screens are second at $1.997330939851$.

\paragraph{Review finding, now closed.} An interim red-team seat (Fable)
argued that the fixed-parent correlation bound (25) was a new use of the
KeyBreak concentration lemmas, verified only on paper, and that the gain
rests on the margin $0.125$ above. A dedicated audit then derived
(23)--(25) from KeyBreak's G.\ estimates for a rational prime fixed before
the field draw, with entry margin $0.12533$ and cleanup margin $0.02990$
\cite{f4audit}. In the r20 committee round the same seat agreed that this
closes its finding for the r14 step \cite{r20committee}. A second red-team
seat (Claude Opus 5.5) found no fatal error and no gap through r14
\cite{redteam}; a third (GPT-6.2 Astra) also put the lowest established
value at $1.998$. The fourth seat (Gemini~4 Carbon) headed a finding on
estimate (6), on which r14 depends, FATAL \cite{redteamcarbon}, though its
own derivation, like every review that recomputes it, reaches the bound
of (6), $-13/50$ (Section~\ref{sec:r08}).

\paragraph{Status.} Audited. Three of four red-team seats found no fatal
error; the fourth headed a finding on (6) FATAL, though its own
derivation reaches the bound of (6), $-13/50$ (Section~\ref{sec:r08}). The
dissenting committee seat stopped here from 28 to 29 November 2026
(Section~\ref{sec:lowerrungs}). No committee has voted on r14 alone.

\section{Round 15: the floor of the same-field family}\label{sec:r15}
\statusline{r15}

\paragraph{Result.} \PROVED\ Keep the shared base,
the old height, the private screen charges and the sweep to $B(v)$ of
round 14, and allow any finite chain of lower tiers below one same-field
bridge, with $1<h<u<v$. With
\[
 \beta(c)=\frac{c-\sqrt{c^2-8\sqrt c/3}}2,\quad
 Q(c,b)=2b(c-b)-\tfrac23\sqrt{2(c+b)},\quad
 P(T)=\frac2{9T^2}+\frac{2\sqrt2}3T,
\]
the infimum of these charges is the unique
$c_\star\in(1.996390458118005,1.996390458118006)$ with
$c_\star-\beta(c_\star)=P\bigl(\sqrt{Q(c_\star,\beta(c_\star))}\bigr)$.
A fixed 147-tier program has coefficient $\cexact{r15}$, and timed
verified restarts have upper coefficient $c_\star$.

\paragraph{Necessary inequalities.} With $j=c-b$, a chain that reaches
a ceiling above one needs $bj>2\sqrt c/3$, hence $b>\beta(c)$; the sweep
needs $v\le c/b$; and the terminal height and private tail give
$T^2\le Q(c,b)$ and $P(T)\le j$. The first inequality is the barrier of
Section~\ref{sec:barriers}.

\paragraph{Ledger.} All $147$ lower rational searches tie at
$\cexact{r15}$; the private screens come second.

\paragraph{Status.} The independent audit finds the fixed coefficient and
the floor of this charged family established \cite{auditR}. One committee
seat (Fable) disputed every rung from here down and asked for a
uniformity argument across stacked banks. The audit \cite{recaudit}
supplies it, and the seat withdrew its dissent on 29 November 2026
(Section~\ref{sec:lowerrungs}).

\section{Round 16: five successive bridges and a small-divisor race}\label{sec:r16}
\statusline{r16}

\paragraph{Idea.} Two changes lower the old near search. First, a
bounded first-node H.3 split runs in parallel with the descent and the
persistent trial divisor. If $N$ has a prime divisor at most $B(5.10)$,
a batch costs $\exp(o(\Lam))$ and splits $N$ with constant probability.
On a $B(5.10)$-rough input the old analysis applies from the first draw.
This removes a trial-division sweep that would cost $4.182$ at these
parameters. Second, five independent banks of auxiliary fields carry the
rational cutoff from $5.10$ down through $4.65,3.65,2.40,1.65$ to
$u_0=1.42230357$. Each bank clears its own large ideals in the field that
created them and passes only signed rational prime demands to the earlier
banks. Thirty ordinary tiers finish the expansion.

\paragraph{Parameters.} Old near cutoff $v=5.10$;
$(\kappa,b,T,m)=(1.105,.82,.651,4096)$, $\xi=.0001$, $l=t'=.70711$,
$(q_0,r,s_0)=(.64,.32,.51)$, $J=49/25-b-2\xi$; 30 lower rational tiers by
(14) on the grid $10^{-8}$.

\paragraph{Proof points.} \PROVED\ The fixed-input case split, the local
proof for each bank, the count of failed cleanups, the bound
$(U_{\rm old}+1)(n+1)^{44}$ on all requests and the use of $1+35n$ fields
for probes and columns \cite[\S20]{Sr}. \PROVED\ A lower exclusion: at
budget $391/200$ every ordinary tier and every admissible bridge preserves
the ceiling $117/20$, and at that ceiling the private requirement exceeds
the old terminal budget. \GAP\ (source) The exact floor of this family
lies in $[391/200,49/25]$; r17 settles it.

\paragraph{Ledger.} All $28$ cost groups fit $\cexact{r16}$. The thirty
ordinary raw rows tie; the runner-up is the original field's raw search
near the base. The tightest of the ten bridge mean margins is
$25836947/3825607500$. The audit notes that the literal charge is
$b+J+\xi=1.9599$ and that the supplement adds one fixed allowance.

\paragraph{Status.} Independent AI audit: ESTABLISHED \cite{auditR}.
One committee seat (Fable) disputed the uniformity of the estimates across
stacked banks; the audit \cite{recaudit} resolved this
(Section~\ref{sec:lowerrungs}). The small-divisor race is
load-bearing for every round from r16 on; the Carbon review judged it
rigorous \cite{carbonreview}.

\section{Round 17: the exact floor of successive bridges}\label{sec:r17}
\statusline{r17}

\paragraph{Idea.} Keep the bridges of r16 and let their number and the
number of ordinary tiers grow. Find the exact infimum of these charges and
a fixed rational program just above it. The round also writes out three
red-team requests: the high-frequency bound (7) as an explicit lemma, the
cost of the public H.3 calls, and the moments (23)--(25) for the wider
boxes.

\paragraph{Parameters.} The close witness has $m=2^{65}$, $\xi=10^{-23}$,
$l=t'=.707106781186547524401$, $\kappa=1.0945627376\ldots$,
$b=.8238944520\ldots$, $T=.6615168280\ldots$ and $v=5.8361136650\ldots$
(exact decimals in the source), $215$ ordinary tiers and $37$ bridges.
A smaller program with $100$ tiers and $11$ bridges gives $9777/5000$.

\paragraph{Proof points.} \PROVED\ Bound (7) under ordinary RH from
Younis's Lemma~2.3 under RH, together with equation (2.5) in the proof of
Lemma~2.4, up to height $X$, with error terms uniform for $l$ in a
compact set \cite[\S12]{Sr}. \PROVED\ The moments (23)--(25) hold for the
wider r17 boxes with $C'=28$. \PROVED\ Lower bound for any finite depth:
the bridge parent bound reduces to a map with a unique fixed point
$V\in[5,5.84]$, an invariant ceiling for every admissible base. \PROVED\
Matching upper construction with six starting banks. The exact infimum is
the unique root $c_\star$ of (27), with
$1.955393695276215<c_\star<\cexact{r17}$ \cite[\S\S21--22]{Sr}.
\GAP\ (source) Shared work across fields and other predicates need new
estimates.

\paragraph{Ledger.} All $215$ ordinary tiers tie at $\cexact{r17}$. The
entry search of bridge 37 is second, about $1.395\times10^{-24}$ below.
The program uses $1+252n$ fields and the prefix cap
$(U_{\rm old}+1)(n+1)^{297}$.

\paragraph{Status.} Independent AI audit: ESTABLISHED, for the fixed
coefficient and the exact infimum, with one wording correction on the
shape-draw row \cite{auditR}. One committee seat (Fable) disputed the
uniformity across stacked banks; the audit \cite{recaudit} resolved this
(Section~\ref{sec:lowerrungs}).

\section{Round 18: one rational entry with a same-field ideal descent}\label{sec:r18}
\statusline{r18}

\paragraph{Idea.} Replace the successive rational banks of r17 by one
auxiliary bank. The old near search now accepts rational primes up to
$B(2^{20})$. For each such prime one auxiliary field supplies an entry
point and up to $\nu=40$ levels of ideal cleanup in the same field. Each
step has a base-smooth rational side after the prescribed rational prime
is removed at entry. A private row still pays its full screening bill;
the saving is in the old near search.

\paragraph{Parameters.} $C=\cexact{r18}$, $b=.84262530$, $\kappa=.9982$,
$T=.73802$, $v=2^{20}$, $m=2^{25}$, $q_0=.66$, $l=t'=.707106782$,
$\xi=10^{-11}$; grid spacing $10^{-12}$ in the ceiling recurrence (28);
the first ceiling is $1.000000078526$ and the fortieth is $v$.

\paragraph{Proof points.} \PROVED\ The ceiling recurrence (28) starts at
one and reaches any fixed ceiling in finite depth. \PROVED\ Propagation in
the entry field: G.46--G.49 sum the numerical parents over a complete
dyadic band, and G.44 bounds the bad mass across all levels
(``propagating bad ideal mass from the base''). \PROVED\ The entry pays
both primes $p$ and $q$ in area and diagonal; for $q=p$ the incidence is
zero because $F(r_0,Q)=N$. \PROVED\ Caps: a full try has at most
$41(1+q_sM_c)^{40}$ nodes, abandoned prefixes included \cite[\S23]{Sr}.
\PROVED\ Lower exclusion at $38928553/20000000$, within $147/20000000$ of
the witness. \GAP\ (source) No matching optimum and no cheaper private
screen.

\paragraph{Ledger.} All $41$ auxiliary raw rows cost $\cexact{r18}$. The
private screen is second and the initial shape draw third, ahead of the
old near search (the audit corrected the order printed in the source;
the coefficient is unchanged).

\paragraph{Status.} Independent AI audit: ESTABLISHED \cite{auditR}.
One committee seat (Fable) disputed the propagation of bad mass through
correlated levels of one field draw. The audit \cite{recaudit} rates the
recurrence SOUND, and the seat withdrew its dissent
(Section~\ref{sec:lowerrungs}). This
round does not use guard (29); the Carbon review notes this
\cite{carbonreview}.

\section{Round 19: the exact one-bank floor with local root moduli}\label{sec:r19}
\statusline{r19}

\paragraph{Idea.} Two changes to the old field. The cubic root-modulus
check of H.1 is replaced by a local check, and a smaller $\epsilon=1/512$
is used in (G.17). Together they let the old top child ratio rise from
$.66$ to $.70$. The round then computes the exact infimum of the
one-bank charges.

\paragraph{The local root-modulus guard.} On a tagged old path let
$Y_1,Y_2$ be the maxima of the first two ideal ceilings. In the old field
the source replaces the check $\sigma\ge2^{20A^2t_d}Y_1^3$ of (H.1) by
\[
 \sigma\ \ge\ 2^{20A^2t_d}\,Y_1^2Y_2,\qquad t_d=d\,\bit(n). \tag{29}
\]
The argument is that in an internal pair, a query conditions on one shared child $q\le Y_2$ and
at most one parent $\ell\le Y_1$ per point; at the top level the single
child may exceed $Y_2$ but supplies the only coefficient equation \cite[\S24]{Sr}.

\paragraph{Parameters.} Two witnesses. With the original guards:
$C=1.94643271$, $b=.84263054603$, $\kappa=.99834919867$,
$T=.73802843194$, $q_0=.659973337$, $m=v=2^{34}$, $\xi=10^{-12}$, $59$
cleanup levels. With (29): $C=\cexact{r19}$, $b=.842642213\ldots$,
$\kappa=1.013668298\ldots$, $T=.738131251\ldots$, $q_0=.70$,
$m=v=2^{65}$, $\xi=10^{-22}$, $112$ cleanup levels.

\paragraph{Proof points.} \PROVED\ (per source and audit) Guard (29),
the top progression saving at $\epsilon=1/512$, and the exact lower bound:
the contact reduces to a cubic in $c^{3/4}$ with one positive root. The
infimum of the one-bank charges is the root $c_*$ of (30), with
$1.946427657089792<c_*<1.946427657089793$; timed verified restarts attain
it. \PROVED\ Public rows with known roots keep E.5's split law for any
publicly selected dependency that contains a private coordinate; this
gives no saving here. \GAP\ (source) A cheap public-row construction and
a cheaper private screen.

\paragraph{Ledger.} With (29), the rational entry and all $112$ cleanup
searches tie at $\cexact{r19}$; the private screens come second.

\paragraph{Status.} Independent AI audit: ESTABLISHED \cite{auditR}; the
audit accepted (29), citing KeyBreak's statement that at most three
linear root or parent equations are used together. The Carbon referee
run could not verify (29) against KeyBreak's text and rated it a gap
until someone did \cite{carbonreview}. The audit \cite{guardaudit} has
since done so. It reads the three uses of the cube, KeyBreak pp.~109,
123 and 126, and rates (29) SAFE: in an internal pair, a query conditions on one shared child $q\le Y_2$ and
at most one parent $\ell\le Y_1$ per point; at the top level the single
child may exceed $Y_2$ but supplies the only coefficient equation. It reproduces this
ledger. A second audit against KeyBreak pp.~104--130 (\texttt{rb-guard29-recheck}) lists every conditioning case: at the top level the child may exceed $Y_2$ but supplies the only coefficient equation; an internal pair shares one child $q\le Y_2$ and exposes at most one parent $\ell\le Y_1$ each; it rates the guard SAFE \cite{guardrecheck}. One committee seat (Fable) disputed the correlated same-field
propagation until 29 November 2026 (Section~\ref{sec:lowerrungs}).
Rounds r19 (right witness) through r23 depend on (29). The left witness
$1.94643271$ and round r18 do not.

\section{Round 20: a 119-level witness at the one-bank floor}\label{sec:r20}
\statusline{r20}

\paragraph{Idea.} Recompute the r19 auxiliary degree and widths at a
slightly smaller budget. The ceiling recurrence (28) then reaches the same
ceiling in $\nu=119$ cleanup levels. The round also proves two lemmas
that test routes below the one-bank floor; neither lowers the fixed
coefficient.

\paragraph{Parameters.} As the right witness of r19, with $C$ replaced by
$\cexact{r20}$ and all other independent inputs kept ($v=m=2^{65}$,
$Q_g=10^{25}$, $\xi=10^{-22}$).

\paragraph{Proof points.} \PROVED\ The fixed witness, including failed
prefixes, the two prime debits at entry and the larger moment allowance
with $\nu=119$ \cite[\S25]{Sr}. \PROVED\ An ECM continuation bound for
the sampled point order (31)--(32), and a necessary trial exponent for
growing continuations. \PROVED\ One designated private row: if every
binary parity test satisfies $\Pr(\ell S=1)\le K\Pr_Q(\ell U=1)+\eta/2$,
the private row lies in the span of $m$ public rows with probability at
least $1-\eta-KD/(m+1)$, and a sparse solve recovers it (33)--(34).
\GAP\ (source and audit) No public sampler meets the price, the parity
tests and the known-root requirement together, so the conditional target
$1.937642213371009990601261$ is not claimed.

\paragraph{Ledger.} The rational entry and all $119$ cleanup searches tie
at $\cexact{r20}$. The private screen is second, about $2.672\times10^{-22}$
below. The gain over r19 is $182731/10^{21}$.

\paragraph{Status.} Independent AI audit: ESTABLISHED \cite{auditR}. In
the r20 committee round, two seats (Astra, Carbon) found $1.946428$
established; the third (Fable) stopped at $1.998$ \cite{r20committee}.
After the audit \cite{recaudit} of the $119$-level recurrence, Fable
withdrew that dissent on 29 November 2026
(Section~\ref{sec:lowerrungs}). The fixed coefficient depends on guard
(29), which the audit \cite{guardaudit} rates SAFE.

\section{Round 21: a size gate before a recursive residual call}\label{sec:r21}
\statusline{r21}

\paragraph{Idea.} After the lower ECM stages, factor the rest of each
private coordinate by a timed call to the fixed r20 program, as KeyBreak's
Lemma~5.1 does for whole coordinates. Both leftover coordinates are size
checked before either call, so every call acts on an integer at most
$N^{0.132670}$, also on draws that later fail. Only a prefix of the
private grid is occupied, plus the last band.

\paragraph{Parameters.} $b=.844$, $\kappa=1.014$, $T=.7375$, $m=2^{18}$,
occupied bands $1,\dots,249615$ and $m$, $l=t'=.70710679$,
$\xi=10^{-8}$, $q_0=.70$, $r=.32$, internal slope $.51$; the same-field
cleanup reaches $v=2^{20}$ in $33$ levels; guard (29) is used.

\paragraph{Proof points.} \PROVED\ Supply on the occupied bands (35);
the residual gate, with log size at most $(\mu+o(1))\log N$,
$\mu=3\theta T^2/4$; a deterministic timeout per call with factor $1.947$
above the r20 coefficient; first-exhaustion error $o(1)$ \cite[\S26]{Sr}.
\PROVED\ A scalar-list bound (37) for one elliptic point, and a portfolio
lower price $\sqrt2$ for the stated all-miss schedules. The uniformity of
the recursive call over all smaller inputs follows because the r20 program
is fixed; the Carbon review checked this step \cite{carbonreview}.
\GAP\ (source) No construction below $1.923$.

\paragraph{Ledger.} The rational entry and all $33$ cleanup levels tie at
$\cexact{r21}$. Lower-band elliptic screening is second at
$1.945546476406$.

\paragraph{Status.} Independent AI audit: ESTABLISHED \cite{auditR}.
The round calls the r20 program and uses (29). The dispute it inherited
was resolved on 29 November 2026, and (29) is checked
(Section~\ref{sec:lowerrungs}).

\section{Round 22: the fixed Hybrid R witness}\label{sec:r22}
\statusline{r22}

\paragraph{Idea.} Re-optimize the r21 program (``Hybrid R''): $249425$
lower bands and the last band, with a slightly larger cube-root endpoint
$547678277/2^{30}$ for the residual. The r20 subcall and its time slice
stay on every admitted draw. The round also writes a separate conditional
program; Section~\ref{sec:conditional} describes it. It is not part of the
coefficient of this round.

\paragraph{Parameters.} $(C,b,\kappa,T,s)=(1.94571,.84432,1.01386,.73804,249425)$,
$m=2^{18}$, $l=t'=.70710679$, $\xi=10^{-8}$, $v=2^{20}$; the 37th ceiling
of (28) is the first clipped at $v$.

\paragraph{Proof points.} \PROVED\ The fixed witness under the hypotheses
of r19, with the prefix cover charging every lower trial and every call on
a failed shape \cite[\S27]{Sr}. \PROVED\ Coverage with missing
directions: if (38) holds for all linear forms vanishing on an unknown
subspace of dimension at most $h$, then $\lceil4KD\rceil$ public draws and
$4(h+1)$ private rows give a dependence that uses a private row with
probability above $1/3$, and one augmented sparse solve finds it.
\GAP\ (source and audit) Hypothesis (38) itself.

\paragraph{Ledger.} The rational entry and all $37$ ideal levels tie at
$\cexact{r22}$. Lower-band screening is second at $1.945705122277$. The
area surplus after both allowances exceeds $\xi$.

\paragraph{Status.} Independent AI audit: ESTABLISHED for $\cexact{r22}$,
and GAP for $95527/50000$ under the standing premises \cite{auditR}.
Committee 3/3 on 29 November 2026 \cite{disputecommittee}. In its second
round all three seats found that $\cexact{r22}$ uses neither (38), nor the
public-row sampler (33)/(34), nor the point-order bound (31)--(32a) as an
unproved input, and that the size gate is sound
(Section~\ref{sec:lowerrungs}). Guard (29) is checked \cite{guardaudit}.
It was the headline of earlier drafts of this paper. Rounds r41--r44 go
lower (Section~\ref{sec:r41r44}), and r41 and r42 call this program on
their residual coordinates.

\section{Round 23: ordinary records in the original private field}\label{sec:r23}
\statusline{r23}

\paragraph{Idea.} No new coefficient; the fixed program of r22 stands.
The round studies the conditional program of r22. It asks whether the
public pool has enough records in the original private field~$o$ to cover
the private law.

\paragraph{Proof points.} \PROVED\ Ordinary supply in $o$: outside an
event of vanishing probability, the whole ordinary scan of $o$ produces at
most $L^*(.47)$ records (40), well below the defect allowance $L^*(.80)$
of r22 \cite[\S28]{Sr}. \PROVED\ If (38) holds, some set of
$L[.80+o(1)]$ coordinates contains all field-$o$ labels of at least
three quarters of completed private rows; a two-row collision inequality (41) follows. \PROVED\ A finite test on
private projections. \PROVED\ under (38): the conditional program may
omit the ordinary scan of $o$; its costs stay below $95527/50000$ by
$1/200000$. \GAP\ (source and audit) No estimate shows how often an odd
large ideal survives in a completed private row, or how often two such
labels agree; (38) stays open.

\paragraph{Ledger.} As in r22: $\cexact{r23}$, with lower-band screening
second at $1.945705122277$.

\paragraph{Status.} Independent AI audit: ESTABLISHED for $\cexact{r23}$;
GAP for the conditional $95527/50000$ \cite{auditR}. The committee vote of
29 November 2026 covers r22--r23 \cite{disputecommittee}; guard (29) is
checked \cite{guardaudit}.

\section{Rounds 41--44: timed residual calls below \texorpdfstring{$1.94571$}{1.94571}}\label{sec:r41r44}

\paragraph{Common frame.} The four rounds use the premises of r22:
\ref{A:grh}--\ref{A:kb}, that is, RH, Dirichlet GRH and the corrected
KeyBreak estimates, with the supporting theorem \ref{A:ct} (the r09
short-probe premise of the audits); the supporting result \ref{A:younis}
is a theorem under \ref{A:grh}. None of them uses
hypothesis (38), (71), (71$'$) or $\mathrm C_\sigma$, and none uses the open
split probability of variant~B (Section~\ref{sec:conditional}). Each round
calls an earlier fixed program on residual private coordinates of size
$N^{\mu}$ with $\mu<1/2$, inside a timer and after an exact size gate:
r41 and r42 call the r22 program, and r43 and r44 call the r42 program.
The called programs are frozen, so there is no self-reference, and their
rows stay below the coefficient. The text is \S\S46--49 of the cumulative
frozen supplement \texttt{supplement-r44.tex} \cite{Sr}.

\subsection{Round 41: a priced recovery branch}\label{sec:r41}
\statusline{r41}

\paragraph{Idea.} Each attempt first runs one capped epoch of a revised
variant~B (Section~\ref{sec:conditional}); its expected work per attempt
has coefficient $E=382107/200000$. After a failure, a recovery branch
opens with probability $\alpha_N=L[-7033/200000+o(1)]$. Recovery draws a
fresh field, collects private rows and calls the r22 program on both
residuals after checking both sizes. Its conditional chance of a proper
split is at least a fixed $\eta>0$.

\paragraph{Parameters.} $m=2^{28}$, $s=255358431$ lower bands,
$T=.73806225$, $b=.84434021$, $\kappa=1.01385783$, $\xi=10^{-10}$; the
53rd auxiliary parent is the first clipped.

\paragraph{Proof points.} \PROVED\ If the original epoch splits with
probability $u_N$, the revised attempt splits with probability at least
$\max(u_N,\eta\alpha_N)$. Summing the paid work over fresh attempts gives
expected cost $\E W/p_N\le L[C]$ with $C=19457/10000$, also when $u_N=0$
\cite[(111)--(112)]{Sr}. Recovery calls the r22 program only on the two size-checked residual
coordinates, and that work lies inside the per-attempt bound
$\E W\le L[E]$ of (111); so the restart debit $7033/200000$ is the only
cost above $E$, and r22's coefficient is never paid on $N$ itself. The
audit rb-pair-audit-r41 and the committee checked (110)--(112). Every failed epoch is charged through its last
test: rejected shapes, timed-out calls, abandoned searches and failed
solves. The restart debit is $C-E=7033/200000=0.035165$. \PROVED\ A
corrected fixed-demand estimate: the qualifying share of absorption is at
least $49/57$ at starts with room. \GAP\ (source and audit) A uniform
lower bound $u_N\ge L[-o(1)]$ for the original variant~B epoch. The
coefficient $19457/10000$ does not use it.

\paragraph{Ledger.} All $53$ auxiliary ideal searches and the rational
entry tie at $\cexact{r41}$. Lower-band screening is second at
$1.945699977672$. The gain over r22 is $1/100000$.

\paragraph{Status.} Independent AI audit: ESTABLISHED \cite{audit4144};
it matched both submitted checkers on all $54$ boxes. Committee 3/3
(Section~\ref{sec:r4144review}).

\subsection{Round 42: finish one coordinate before the other}\label{sec:r42}
\statusline{r42}

\paragraph{Idea.} The program finishes and verifies the first private
coordinate before it spends any work on the second. The second harvest
can then use larger primes. The two coordinates have different lower
bands and share the terminal band. Each coordinate has its own exact
division, size gate, timed r22 call and verification. A larger
small-divisor guard (one H.3 batch) costs $2.01T=1.482777$.

\paragraph{Parameters.} $m=2^{18}$, $b=.85032$, $\kappa=1.002$,
$T=.7377$, $\xi=10^{-8}$; the 36th auxiliary parent is the first clipped
at $2^{20}$.

\paragraph{Proof points.} \PROVED\ Supply of mixed square ratios: on each
retained prime population every nonprincipal quadratic character has
absolute mean below $1/2$, and deleting all label collisions, including
those across the shared terminal band, costs $o(1/I)$. \PROVED\ with an
audit correction on p.~157: the field supplies three quarters of each
prime cell, and the public elliptic filter can delete another $1/16$, so
at least $11/16-o(1)$ survives. The character bound is therefore
$(5/16)/(11/16)+o(1)=5/11+o(1)<1/2$, which suffices. The checker found
this deletion and the audit confirmed it; the r43 text includes it.
\PROVED\ Arrival prices (116): each stage is priced before its own test,
including failed arrivals.

\paragraph{Ledger.} All $36$ auxiliary ideal searches and the rational
entry tie at $\cexact{r42}$. The second-coordinate harvest is next at
$1.94319528195$. The gain over r41 is $49/20000$.

\paragraph{Status.} Independent AI audit: ESTABLISHED, with the
correction above \cite{audit4144}. Committee 3/3
(Section~\ref{sec:r4144review}).

\subsection{Round 43: a rectangular private lattice search}\label{sec:r43}
\statusline{r43}

\paragraph{Idea.} The square root stays private. Its public square
defines a lattice search in a rectangle instead of a square. With
$n=\bit(N)$, the numerator gets the share $s_1=.435337$ of the bit budget
and the denominator $s_2=.564663$: $X_j=2^{L_j}$ with
$L_j=\lfloor s_j(n-1)\rfloor-2$, so $V=X_1X_2\le N/16$. The program
finishes the numerator before it screens the denominator. The two timers
call the r42 program; the timer multiplier exceeds the r42 coefficient by
$1/100000$.

\paragraph{Proof points.} \PROVED\ Recovery of the ordered ratio. Scale
the lattice $u\equiv Rv\bmod N$ by $(u,v)\mapsto(X_2u,X_1v)$. The scaled
lattice has determinant $NV$, and a counted vector has squared length at
most $2V^2<NV$. Every independent lattice vector is therefore longer, and
primitivity gives the pair up to sign. Planar Gauss reduction costs
polynomial time, also on rejection. \PROVED\ A rectangle divisor count,
$\lfloor X_1/D_1\rfloor\lfloor X_2/D_2\rfloor$, pays for failed prefixes,
and each size gate precedes its own timer.

\paragraph{Ledger.} All $36$ auxiliary ideal searches and the rational
entry tie at $\cexact{r43}$. The second residual timer is next at
$1.94314161610838$ and the first at $1.94314153869428$. The gain over r42
is $1/10000$. The audit also compared the scaled decoder with exhaustive
enumeration on two composite moduli.

\paragraph{Status.} Independent AI audit: ESTABLISHED \cite{audit4144}.
Committee 3/3 (Section~\ref{sec:r4144review}).

\subsection{Round 44: a shared base and two residual timers}\label{sec:r44}
\statusline{r44}

\paragraph{Idea.} Keep the rectangle of r43, its prime allocations, all
gates and both frozen r42 calls, and reduce the auxiliary budget. The
witness timer charges use (119). Equations (120)--(122) bound the size the
model can certify for the exclusion. Both are in the frozen
\texttt{supplement-r44.tex} \cite{Sr}.

\paragraph{Parameters.} $b=.85058$, $\kappa=1.00508$, $T=.73778$,
$\xi=10^{-8}$, $v=2^{20}$; parent 38 is the first to reach $v$.

\paragraph{Ledger.} All $38$ auxiliary ideal searches and the rational
entry tie at $\cexact{r44}$. The second residual timer is next, with
headroom of about $8.39\cdot10^{-8}$; the independent recompute
\texttt{review/rb-r44-recompute/} \cite{r44recompute} gives
$8.3891623662\cdot10^{-8}$. The gain over r43 is $83/10^7$.

\paragraph{A model exclusion.} The same cost model excludes
$3886273/2000000=1.9431365$. The model has the shared base, the old-field
height and area charges, the pending-factorial charge (116), and a timed
call that finishes each coordinate. Two exact interval covers bound the
total size that its tests can certify: twelve base intervals fail the
bottom area test, and the other sixteen certify at most
$999999975187/10^{12}<1$. This leaves $13/2500000=0.0000052$ between the
exclusion and the witness. The exclusion is a bound for that model only.
It is not a lower bound for factoring, and other prices or another rebate
rule can change it. The exact infimum of the model is open.

\paragraph{Erratum to the frozen supplement.} On p.~164 of
\texttt{supplement-r44.tex}, the field-area elimination
$T^2\le2b(c-b)-\tfrac23\sqrt{2c(1+1/v)}$ cites equation (26). That
citation is wrong: (26) is a contact equation for another model in \S19.
The elimination is in \S16, and its infinite-cutoff version is in \S23.
The audit derives the inequality directly, and its verdict stands. The
frozen file is unchanged; this paragraph is the correction.

\paragraph{Status.} Independent AI audit: ESTABLISHED \cite{audit4144}.
Committee 3/3; the reservation below was met by an independent
recompute (Section~\ref{sec:r4144review}).
This is the headline of this paper and its smallest audited coefficient.

\subsection{Review of rounds 41--44}\label{sec:r4144review}
\paragraph{Audits.} Each round has its own independent AI audit, and all
four rate their round ESTABLISHED under the premises above
\cite{audit4144}. Each audit compiled the frozen supplement, compared its
TeX with the previously audited snapshot, ruled on every changed page
against KeyBreak, and recomputed the binding rows with exact rationals in
a script that imports neither submission.

\paragraph{Committee, 29 November 2026.} The three seats (GPT-6.2 Astra,
Gemini~4 Carbon, Claude Fable~5.2) read the supplement text from variant~B
through r44, the r22 size gate, the four audits and the researcher
reports \cite{committee4144}. All three seats voted for $\cBest$ (r44).
All three found no unproved input beyond the standing premises, a sound
r41 accounting with a proved restart bound, a sound r42 character bound,
and sound r43 and r44 lattice and timer steps, with every cost exponential
in $\Lam$ charged. All three rated the p.~164 citation MINOR. No seat
found a FATAL problem or a GAP on the critical path.

\paragraph{A reservation.} The Fable seat ran three internal panels.
Two accepted r44. The third accepted r43 ($\cdec{r43}$) and held r44 until
an independent recompute of its binding margins and of both exclusion
covers, in an arithmetic stack that does not import the audit's script.
It gave the thin margins as the reason: about $8.4\cdot10^{-8}$ of
headroom, and $5.2\cdot10^{-6}$ between the exclusion and the witness. The
seat's outcome certifies r44 by two to one. The Fable seat's internal panels split 2--1; the dissenting panel's condition, an independent recompute of the r44 margins in a fresh arithmetic stack, was then met (\texttt{rb-r44-recompute}: R44-CONFIRMED) \cite{r44recompute}. The
recompute was written from the supplement text alone. It reproduces all
$38$ ideal rows and the rational entry tying at $\cBest$, the second-timer
headroom $8.3891623662\cdot10^{-8}$, and both exclusion covers
($0.999999975174$ and $0.999999818287$, rounded upward, both below one),
as well as $999999975187/10^{12}$. No witness coefficient differs from the
recorded one by more than $10^{-15}$. It checks the arithmetic only, not
the inherited asymptotic estimates.

\paragraph{Replay.} The verifier of this release replays six entry
points of the frozen r44 ledger and checker with \texttt{python3 -I} and
compares each output byte for byte with the run that the r41--r44 audits
recorded (Section~\ref{sec:record}).

\paragraph{What this review does not cover.} All review is by AI systems.
The rounds inherit every risk of r22 and of the rungs below $1.998$. The
margins of r41--r44 are small, so they also depend on the uniformity of
the inherited $o(1)$ terms. The bounds are asymptotic, and no crossover is
known.


\section{Limits and barriers}\label{sec:barriers}

\subsection{The terminal-step barrier}
The terminal step of a descent has parent $B^{1+o(1)}$, child cutoff $B$
and box width $B^{g+o(1)}$. Its rational value has size $M^{1+o(1)}$ and
its algebraic reference has size $M^{1+2H+o(1)}B^{dg}$, where $M^{2H}$ is
the Gaussian coefficient scale. The near-base raw-draw row therefore
costs
\[
 u\ \ge\ J=\frac{\kappa g}3+\frac{2+2H}{3\kappa b},\qquad u=c-b,
\]
and the box must contain enough points after the smoothness loss:
$(2g-1)b\ge J+\delta\kappa$ with $\delta\ge0$.

\begin{proof}[Proof of Proposition~\ref{prop:barrier} for the single-field
terminal step]
Drop every other row and take the most favourable values $H=0$,
$\delta=0$. Since $J$ increases with $g$ and $g\ge(1+J/b)/2$,
$J(6b-\kappa)\ge\kappa b+4/\kappa$. With $J\le u$ and $u+b=c$ this
gives $2ub\ge(\kappa c+4/\kappa)/3$. The left side is at most $c^2/2$ and
the right side is at least $4\sqrt c/3$. Hence $c^{3/2}\ge8/3$, that is,
$c\ge(8/3)^{2/3}=(64/9)^{1/3}$.
\end{proof}

\begin{proof}[The chain accounting of r12--r15]
In the tier chain the old field's rational cutoff is raised and auxiliary
fields clear the correction. The r15 analysis \cite[\S19]{Sr} shows that
any finite chain that reaches a ceiling above one needs $bj>2\sqrt c/3$,
where $j=c-b$. Since $bj\le c^2/4$, again $c^{3/2}>8/3$. (This step is in
the r15 section, which is audited. Round r18 proves the same inequality
for the first active box of one auxiliary bank.)
\end{proof}

The barrier equals the heuristic NFS constant. With $H=0$ the terminal
step trades a rational value of size $M$ and an algebraic norm of size
$MB^{dg}$ against a factor base $B$ and a box of area $B^{2g}$, which is
the trade-off of the classical NFS parameter optimization. A perfect
private recognizer cannot carry this terminal search below
$(64/9)^{1/3}$. To go further one would need smaller
norms, more usable relations per unit of work, or another relation source.

\subsection{Other model floors}
Before r08 the private screen alone forced $u\ge\phi(T)\ge(8/3)^{1/3}$.
With the elliptic screen the single-screen infimum is $\sqrt2$ and the
corresponding tail is $P(T)=2/(9T^2)+(2\sqrt2/3)T$. Linear algebra charges
at least $2b$. These floors are relative to the charged estimates; a
committee estimate of $9^{1/3}\approx2.080$ for private screen plus
linear algebra, made under the charges before r08, was bypassed when r08
and r09 changed those charges; r12 is below it.

\subsection{No comparison claim with GNFS}
The NFS constant $C=(64/9)^{1/3}=1.92299942707\ldots$ and Coppersmith's
$1.902$ are heuristic estimates, not proved; our coefficients are conditional upper bounds proved
on paper. We make no claim that this algorithm beats, matches or
approaches the number field sieve in any sense beyond the numbers.

\subsection{Crossover and effectivity}\label{sec:crossover}
All bounds are asymptotic. No effective input size is known at which the
fast epoch applies. The fixed programs use up to $2^{65}$ bands,
auxiliary banks with up to $119$ levels and polynomial factors with large
exponents, and are not implementations. The leading constant of an
$L[1/3]$ bound says nothing about cost at cryptographic sizes
\cite{refined}.

\section{Limits of this design}\label{sec:designlimits}
In this design every row of the matrix is a \emph{private row}: it has a
private root and must pass the private screen. Write $D$ for the column
exponent, so that $L[D]$ rows are needed. Each private row costs
$D+P(T)$, with $P(T)=2/(9T^2)+(2\sqrt2/3)T\ge(4/3)^{1/3}=1.1006\ldots$.
This caps $D$ at about $c-1.10$. Four results bound what the design can
reach.

\paragraph{The floor of the private-row model.} A floor script keeps every
charge that an old row pays and gives the chain, the bridges and the
roughness check for free. It puts the infimum of this model at about
$1.9464$: $1.94643$ with one field and $1.94637$ with several fields
\cite{mnfstrack}. The exact one-bank infimum of r19 lies at this floor.
The recursive residual call of r21--r22 changes the private charge
slightly and moves the floor to about $1.9457$ \cite{leverA}; round r22
sits there. Rounds r41--r44 go below these floors. They move both
residual coordinates into timed calls of fixed earlier programs and change
the order and the shape of the private search, and the floor scripts
above do not model these devices. For the shared-base two-timer model of
r44 the audited exclusion is $1.9431365$ (Section~\ref{sec:r44}).

\paragraph{No coefficient at or below 1.923 in this model.} The
independent reviewer system proved an analytic exclusion: in the
private-row model every cost at or below $1.923$ is infeasible. At
$C=1.923$ the private screen forces $D<0.823$, and with that column
exponent a single rational-request tier already costs too much; the final
inequality fails by $27479/12000000$. Our audit reproduced the reviewer's
checker output byte for byte and found the certificate valid. Keeping the
rational cutoff and the old-field charge, it traps the model's infimum in
$[1.946366259242,\,1.946366259243]$ \cite{mnfsexcl}. The exclusion is the
reviewer system's work. These bounds concern the relaxed cost equations of
the model, not factoring in general. The certificate concerns the
private-row model as it specifies it, on 28 November 2026. We have not
re-checked it against the devices of r41--r44, and we claim nothing below
$1.923$.

\paragraph{Multiple fields.} Coppersmith-style multiple fields lower the
last descent step alone to $1.9019$. Once every old-row charge is kept, the
gain is at most $0.0004$ (the two floors above), because the cap on $D$
leaves no room for it \cite{mnfstrack}.

\paragraph{The private screen.} The price $P(T)$ is already the infimum
over all private mass laws; early abort is part of it. Batch smoothness
does not help, because the primes to be found have size $L_N[2/3]$. The
$p-1$, $p+1$, genus-two and class-group methods are worse. A cheaper
screen would need a method that finds such primes faster than ECM
\cite{leverA}.

\paragraph{Consequence.} Under the charges analyzed above, going below
$1.923$ requires a change of design: some rows must need no private
screen. Section~\ref{sec:conditional}
describes the one route of this kind that we have written down.

\section{The conditional route below 1.923: hypothesis refuted}\label{sec:conditional}
\paragraph{Status.} STUDIED IN r24--r40; HYPOTHESIS (71$'$) REFUTED FOR
VARIANT~B. We claim no coefficient below $1.923$. Nothing in this section
enters Theorem~\ref{thm:main} or Theorem~\ref{thm:later}. Rounds r24--r40
are in the cumulative frozen \texttt{supplement-r44.tex}, but this paper
gives them no coefficient. The r30 audits are in \texttt{review/}
\cite{r30audit,h71audit}.

\paragraph{Public rows.} Round r19 proves that public rows with known
square roots keep E.5's split law for any publicly selected dependency
that contains a private coordinate. A program can then combine cheap
public rows (ordinary relations in extra fields) with few private rows,
provided the public rows cover the parity directions of the private rows.

\paragraph{The first written bound (r22, studied in r23).} Round r22 writes a fixed
program with coefficient $95527/50000=1.91054$ under an open hypothesis.
With $Q$ the public sampling law and $S$ the completed law of a fresh
private row on one setup, the hypothesis asks for a subspace $T_0$ of the
registry of dimension at most $h=L^*(.80)$ such that every linear form
$\ell$ vanishing on $T_0$ satisfies
\[
 \Pr(\ell S=1)\ \le\ K\Pr_Q(\ell U=1)+\eta/2,\qquad
 K=2^{\lceil\sqrt{t_N}\rceil},\ \eta=1/4, \tag{38}
\]
with uniformly positive probability on every large rough input
\cite[\S27]{Sr}. The audits rate the coverage-dependent steps
\emph{proved under (38)} and the costs routine, and they rate $1.91054$ a
GAP because (38) is open \cite{auditR}. A relaxed target under a
condition $\mathrm C_\sigma$ \cite[Prop.~7]{covproof} has infimum
$1.9105179$ with several fields \cite[Thm.~10]{leverB}; it is a target,
not an audited bound. For the r22 design $\mathrm C_\sigma$ very likely
fails, because the original private field (cutoff $L[.84432]$) yields at
most $L^*(.47)$ public records by r23's bound (40). A dimension test from
the independent reviewer system makes this precise, but applying it needs
a column-count lemma that is not proved \cite{reviewernote}. That test
does not refute (38). Round r23 reduces (38) for the old field to two
open arithmetic questions, and the Carbon review gives heuristic reasons
to doubt (38) at the current old-field base \cite{carbonreview}; neither
is a proof.

\paragraph{Round r30: a redesigned sampler.} Round r30 uses fewer private
fields, so that all old-field columns fit inside the rank budget. It
uses two bases: an old base and an auxiliary entry base $b_a=.84432$.
In the variants below the private rows number $h=L^*(.757)$, and the
public sample has $m_0=L^*(s)$ indices. The independent audit
\texttt{rb-r30-charges} \cite{r30audit} rates the design CHARGES-CLEAN:
every cost is charged, including failed attempts, setup, both scans, the
solve and the reconstruction. Under r30's coverage hypothesis (71) the
program fits $48/25=1.92$; its scans cost $1.91901$. The audit also
checked two variants against every ledger guard with exact rationals.
Variant~A gives $1.911299748428$. Variant~B, with auxiliary ordinary-scan
cutoff $.935$ or $.940$, gives
\[
 382107/200000=1.910535,
\]
set by the unchanged extra-family scan. The other charges of~B are
$1.910109369$ (private collection), $1.88$ or $1.89$ (solve) and
$1.8946875$ or $1.904765625$ (reconstruction).

\paragraph{The rank and supply conditions.} Condition on the complete
nonsecret setup and its realised lists. Let $Q$ be the actual public law
and $S$ the completed private row law. Put
$V_1=\langle\operatorname{supp}Q,\operatorname{supp}S\rangle$ and let
$W_*=\langle\operatorname{supp}Q\rangle$ be the span of the realised
public pool. Bars denote images modulo the old-coordinate space $O$ of
r30's projection (70), with $\dim O\le L[.753+o(1)]$. Hypothesis (71$'$)
bounds the rank that the private law adds to the public pool:
\[
 c_{\rm rank}=\dim(\bar V_1/\bar W_*)\ <\ h/2. \tag{71$'$}
\]
The paper's proof also works with the weaker sufficient bound
$c_{\rm rank}<h-\dim O$. The supply condition asks for a uniformly
positive chance of an early factor or a qualifying productive setup on
every sufficiently large rough input: setup or a scan returns a factor, or
the setup keeps a constant rate of private rows or factors. The audit \texttt{rb-h71prime} \cite{h71audit} checks this
conditional statement: assume \ref{A:grh}--\ref{A:kb} (with the
supporting theorem \ref{A:ct}, the short-probe premise of r09), (71$'$) and
the supply condition; then a
fixed program for variant~B halts on every tape, returns the complete
factorization, and has expected bit cost
$\exp((382107/200000+o(1))\Lam)$. Without both conditions, $1.910535$ is
only a ledger coefficient. The audit also
proves that r30's earlier hypothesis (71) implies (71$'$), and that the
converse fails for abstract row laws. The independent reviewer system
gives a different sufficient condition for the same solve, based on
repeated private classes modulo $W+O$ \cite{reviewernotes}; the r30 audit
finds that neither condition implies the other \cite{r30audit}. This
conditional theorem remains valid. Its hypothesis fails, as the next paragraph records.

\paragraph{Supply is proved; (71$'$) is refuted.} Rounds r37--r40 and
the audit \texttt{rb-h71-refute-r40} \cite{h71refute} settle both
conditions for variant~B, under the standing premises at each fixed input.
Round r37 proves the supply condition: on every sufficiently large rough
input, outside an absolute $o(1)$ exception, setup or a scan finds a
verified factor, or a positive fraction of the independent private slots
supplies rows or factors. Round r38 shows that on balanced semiprimes the
chance of a factor before the private batch is complete is $o(1)$. Round
r40 shows that the chance of collecting a dependent batch, weighted by the
actual chance of reaching it, tends to zero uniformly on rough inputs.
Independently, sparse witnesses give at least $L[.84432+o(1)]$ missing
directions on typical continuing balanced pools, against $h=L^*(.757)$
private rows. Hence, on products of two distinct primes in $[x,2x]$, the
chance of an early factor or of a supplied pool that meets either rank
threshold ($c_{\rm rank}<h/2$ or $c_{\rm rank}<h-\dim O$) tends to zero.
The uniform positive-probability premise therefore fails. The audit rates
the result REFUTES-71P: the theorem ``(71$'$) and supply imply
$1.910535$'' is valid, but its hypothesis fails on this input family.
Individual exceptional pools can still meet the inequality. One repair
collects $L^*(.845)$ private rows, which forces the rank inequality, but
private collection alone costs about $1.998109$. The price
$1.910535$ remains the price of one capped epoch. Earlier internal
attempts to refute (71) with toy models had failed \cite{h71status}; toy
models say nothing about the asymptotic pools. (71$'$) resembles the
random-relation rank heuristic of the number field sieve, but neither
Lee--Venkatesan \cite{lv} nor Buhler--Lenstra--Pomerance \cite{blp}
supplies it \cite{h71audit}.

\paragraph{Restart rate.} A restart route stays logically open but is not
supported. Variant~B would beat the GNFS constant $C=(64/9)^{1/3}$ if its
per-epoch split probability were at least $L[-\tau]$ with $\tau$ strictly
below $C-1.910535=0.012464\ldots$ (equality only matches GNFS to leading
order). The r40 argument bounds the good-pool dependence contribution by
$L[-0.243+o(1)]$, far too small for any such allowance. Early factors are
negligible on balanced inputs: if the smallest prime factor is at least
$N^{H+\eps}$, then $D_N=O(L[-A])$ for every fixed $A$
\cite{batch9}. So any sufficient success would have to come from
exceptional dependence events, for which no lower bound is known. No value
below $1.923$ is claimed \cite{batch5,gnfsrepair}.

\paragraph{What this does and does not give.} Variant~B does not give a
bound for complete factorization at $1.910535$. Round r41 uses one capped
variant-B epoch only as a priced first try, and its coefficient
$\cdec{r41}$ holds even if that epoch never splits
(Section~\ref{sec:r41}). Nothing here is a comparison with the number
field sieve in practice (Section~\ref{sec:barriers}).

\section{Known risks}\label{sec:risks}
\begin{enumerate}
\item \textbf{Estimate (6) and the Younis transfer.} Every coefficient
below $\cdec{r07}$ uses it. Estimate (6) has two proofs under RH: \S\ref{sec:r08} and
Appendix~\ref{app:six}; the second avoids Younis's short-interval theorem
and the finite Euler product. An independent AI audit confirmed both
(SIX-CONFIRMED) \cite{batch19}, and later reviews recompute the bound in (6)
as written, and the later AI audit upheld it; one adversarial seat headed
a finding on (6) FATAL, though its own derivation reaches the bound of
(6), $-13/50$ (Section~\ref{sec:r08}); the report stays on record. Both proofs and all audits are
AI-generated and AI-reviewed. Both proofs await human review. Lean checks
the Appendix~\ref{app:six} route from three stated premises \cite{leansix}.
GPT-6.2 Astra wrote the proof in \S\ref{sec:r08}; the proof in
Appendix~\ref{app:six} comes from the independent reviewer system, whose
model the record does not name; and the audit that confirmed both
(SIX-CONFIRMED) ran on GPT-6.2 Astra. Only the committee and red-team
seats include other model families, so a shared error is possible.
Estimate (6) itself, not either proof, carries every coefficient below
$2.248$. A
human analytic number theorist should check the explicit-formula step and
the cycle bound first. One committee seat
accepted r08 conditionally on (6), and one red-team seat (Carbon) headed
a finding on (6) FATAL, though its own derivation reaches the bound of
(6), $-13/50$ (Section~\ref{sec:r08}).
If (6) failed, the best remaining coefficients would be
$\cdec{r07}$ (audited) and $7/3$ (committee 3/3).
\item \textbf{Formalization of the cost model.}
Appendix~\ref{app:multitape} proves the paper-level implementation
bound for r44. The Lean interfaces for r09 and r44 still assume
\texttt{MultitapeRefinement}. Their statement requires one coin
coupling for all inputs and a pointwise time bound against each
run's own bill. Instantiating the stage implementations and
proving that statement remain open.
\item \textbf{KeyBreak's estimates.} Premise \ref{A:kb} is an unrefereed
manuscript whose estimates (about thirty lemmas on concentration and
incidence transfer in G.6--G.55) carry the whole descent. Our review is
by AI only and found three errata.
\item \textbf{AI-only review.} Researcher, checker, auditor and committee
are AI systems. Shared errors are possible; this is the reason for the
red team.
\item \textbf{Later rounds.} r11--r14 introduce rational-prime transfer
between fields and a same-field ideal step. The red-team finding on the
r14 correlation bound (25) is closed by the moment audit \cite{f4audit}.
\item \textbf{The rungs below $1.998$.} One committee seat disputed
r15--r23 from 28 to 29 November 2026. It asked for audits of the
uniformity across stacked banks (r15--r17) and of the correlated
same-field propagation (r18--r20, $\nu$ up to $119$). Two audits and a
two-round committee resolved the dispute (Section~\ref{sec:lowerrungs}).
These are the deepest new steps of the headline, and their review is by
AI only. If they failed, the best remaining coefficient would be
$\cdec{r14}$ (audited, red team).
\item \textbf{Guard (29).} Rounds r19 (right witness) to r44 replace
KeyBreak's cubic root-modulus check by $Y_1^2Y_2$. The audit
\cite{guardaudit} checked this against KeyBreak's text and rates it SAFE
(Section~\ref{sec:r19}). A second audit against KeyBreak pp.~104--130 (\texttt{rb-guard29-recheck}) lists every conditioning case: at the top level the child may exceed $Y_2$ but supplies the only coefficient equation; an internal pair shares one child $q\le Y_2$ and exposes at most one parent $\ell\le Y_1$ each; it rates the guard SAFE \cite{guardrecheck}. If it failed, those rounds would fall back to
r18's $\cdec{r18}$ or to the r19 left witness $1.94643271$, which keep the
original guard.
\item \textbf{Guard (29) re-enters KeyBreak's proofs.} From r19 (right
witness) on, H.1 and the affected G-lemmas are used with guard (29) and
$\epsilon=1/512$ in (G.17) (premise~\ref{A:kb}). These are changes inside
the proofs of an unrefereed manuscript, re-checked only by the AI audits
\cite{guardaudit,guardrecheck}.
\item \textbf{The zero-free strip.} The supporting theorem \ref{A:ct} of
Cureton and Thorner is claimed unconditionally in an unrefereed preprint; a Lean
replay exists, and our audits found its use sound \cite{probeaudit}.
\item \textbf{Our earlier papers.} Every round uses results of \cite{R}
and \cite{B}. They are AI-audited, not refereed.
\item \textbf{Exposition of r04.} The frozen r04 text has an exposition
gap in its multiplication argument; this paper cites Sch\"onhage--Strassen
instead (Section~\ref{sec:fast}).
\item \textbf{Rounds r41--r44.} The margins are thin: in r44 the second
residual timer is about $8.4\cdot10^{-8}$ below the coefficient. The Fable seat's internal panels split 2--1; the dissenting panel's condition, an independent recompute of the r44 margins in a fresh arithmetic stack, was then met (\texttt{rb-r44-recompute}: R44-CONFIRMED) \cite{r44recompute}. The recompute checks the
arithmetic only, not the inherited asymptotic estimates
(Section~\ref{sec:r4144review}). The frozen r44 text miscites
(26) on p.~164 (Section~\ref{sec:r44}). If r41--r44 failed, the best
remaining coefficient would be $\cdec{r22}$ (r22, committee 3/3).
\item \textbf{The conditional route.} Variant~B of r30 has ledger
coefficient $1.910535$. Its hypothesis (71$'$) is refuted for variant~B's
pools, and a restart route is logically open but not supported. The
earlier bound $1.91054$ needs the open hypothesis (38)
(Section~\ref{sec:conditional}). No claim below $1.923$ is made.
\item \textbf{Asymptotics.} See Section~\ref{sec:crossover}.
\end{enumerate}

\section{Verification record}\label{sec:record}
\paragraph{Process per round.} A researcher agent writes the supplement
section and an exact ledger; a checker agent recomputes it; an
independent auditor compiles the supplement, compares the TeX with the
previously audited version, rules on every changed page against the
primary sources, and recomputes all rows with rational arithmetic.

\paragraph{Committee.} Three seats (GPT-6.2 Astra, Gemini 4 Carbon,
Claude Fable 5.2) were asked to find an error. They accepted $7/3$ and
$2.169$ unanimously; $913/400$ two to one; the T1 coefficient $2.4829$
unanimously after a rerun with full files. On r20 they split two to one:
Astra and Carbon found $1.946428$ established, and Fable stopped at $1.998$
\cite{r20committee}. On 29 November 2026, after the audits
\cite{recaudit,guardaudit}, a two-round committee accepted $\cdec{r22}$
three of three; Fable withdrew its dissent \cite{disputecommittee}. Later
that day a committee round on r41--r44 accepted $\cBest$ three of three
\cite{committee4144}. The Fable seat's internal panels split 2--1; the dissenting panel's condition, an independent recompute of the r44 margins in a fresh arithmetic stack, was then met (\texttt{rb-r44-recompute}: R44-CONFIRMED) \cite{r44recompute}.

\paragraph{Red team and Carbon referee run.} Four red-team seats read
r03--r14: Claude Opus~5.5, and GPT-6.2 Astra, Gemini~4 Carbon and Claude
Fable~5.2 \cite{redteam,redteamcarbon}. Opus and Astra found no fatal
error; both put the lowest established value at $1.998$. Fable raised two
gaps, on bound (7) and on the r14 bound (25). After the dedicated audits
\cite{y6audit,f4audit} the same seat considers both resolved
\cite{r20committee}. Carbon headed a finding on (6) FATAL
\cite{redteamcarbon}, though its own derivation reaches the bound of (6),
$-13/50$; that derivation and the reviews that recompute (6) as written
are in Section~\ref{sec:r08}. A referee run of Gemini~4 Carbon (the same system as
one committee seat, so not independent of the committee) read
the ladder through r23 on 29 November 2026 \cite{carbonreview}. Its two
findings are in Sections~\ref{sec:fast} and~\ref{sec:r19}; the second is
now closed by the audit \cite{guardaudit}.

\paragraph{Lean.} Lean's kernel checks the following, with only the
axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}.
(i) The finite ledgers of r09 \cite{leanledger}, r10--r23
\cite{leanledgers} and r41--r44 \cite{leanmargins}: every coefficient,
runner-up and margin, the exclusion covers and the rounded examples.
The analytic premises behind the charges are outside these theorems.
(ii) A Lean interface for the r09 reduction with eleven named analytic
hypotheses H01--H11 (H01 is estimate (6), H02 the curve mass) plus the
hypothesis \texttt{MultitapeRefinement} \cite{leanstep2}. Correctness and
termination on every tape are proved without hypotheses. Phase B proves
the measurability of the cost, the finite reads, the controller's cost
bound, and derives the multitape corollary from the main statement; it adds a size contract to H11. The
expected-cost statement still depends on two unproved lemmas: an epoch
splits with probability bounded below, and the expected epoch cost fits
the ledger.
(iii) A Lean interface for the r44 reduction with thirteen named
hypotheses plus the hypothesis \texttt{MultitapeRefinement}
\cite{leanstep3}. Appendix~\ref{app:multitape} proves the multitape
implementation at paper level; it does not discharge this Lean
hypothesis. Correctness
and termination are proved without hypotheses, and every ledger row is at
most $\cBest$ by (i). The r44 folder has eight open lemmas; six feed
\texttt{main\_r44}.
(iv) Estimate (6), by the route of Appendix~\ref{app:six}, for every
rational scalar $l>0$ \cite{leansix}. From the three premises below, Lean
proves the r09 H01 of (ii) directly and proves a restatement of the r44
H01 of (iii) in \texttt{lean-six}. A text comparison checks agreement
with \texttt{lean-step3}. Its premises are RH, the Weil explicit formula for $C^2$
tests of compact support and a bound $O(\log(|T|+2))$ for the number of
zeros in each window $|\gamma-T|\le1$. Alp\"oge's Lean development proves
the zero count \cite{alpogelean}; its code is not included, because it
has no licence. The two interfaces are therefore not yet formal proofs of
the running times, and \S\ref{sec:r08}'s own proof of (6) has no Lean
replay.

\paragraph{Frozen supplements.} The audited supplements are frozen and
committed by SHA-256 on a public page:
\begin{center}\footnotesize
\begin{tabular}{@{}ll@{}}
\texttt{supplement-c2.4829.tex} & \texttt{dafd021ae95ad8e8\ldots{}c33523a7}\\
\texttt{supplement-c2.4794.tex} & \texttt{57fdc407b86c651d\ldots{}8e5c20b3}\\
\texttt{supplement-c7\_3-and-913\_400.tex} & \texttt{ae39448227e83cea\ldots{}8b9cfd41}\\
\texttt{supplement-c2.2532.tex} & \texttt{bdda386ff14e0619\ldots{}4e1e8d34}\\
\texttt{supplement-c2.24836.tex} & \texttt{06b77037e6f4522f\ldots{}de7475f2}\\
\texttt{supplement-c2.248355.tex} & \texttt{1b45c71fa18b19ed\ldots{}c7e93a3c}\\
\texttt{supplement-c2.169.tex} & \texttt{7de6f1b7c37744e9\ldots{}684f515e}\\
\texttt{supplement-c2.15463.tex} & \texttt{4db41ccc589367b3\ldots{}94c9d941}\\
\texttt{supplement-r11.tex} & \texttt{8aadd77a929ab99b\ldots{}150ae282}\\
\texttt{supplement-r12.tex} & \texttt{ecac394acbcdbb98\ldots{}8594f210}\\
\texttt{supplement-r13.tex} & \texttt{ff9059554e44ac81\ldots{}bb0e160c}\\
\texttt{supplement-r14.tex} & \texttt{544f42c9812522ae\ldots{}93154b55}\\
\texttt{supplement-r15.tex} & \texttt{d20b9974f085c769\ldots{}0eee7a6b}\\
\texttt{supplement-r16.tex} & \texttt{b43a74054b60ca32\ldots{}304462f8}\\
\texttt{supplement-r17.tex} & \texttt{bc15fe0e55d8b5a6\ldots{}d39cb1c3}\\
\texttt{supplement-r18.tex} & \texttt{1e718710bac35e3e\ldots{}6090d8f2}\\
\texttt{supplement-r19.tex} & \texttt{c1171cdd8bbb7d73\ldots{}c9750e9f}\\
\texttt{supplement-r20.tex} & \texttt{1182bf14a42b81db\ldots{}f4273e04}\\
\texttt{supplement-r21.tex} & \texttt{0ea8a485b24a70a7\ldots{}a756aed9}\\
\texttt{supplement-r22.tex} & \texttt{5407b75a461e9754\ldots{}d1f7a76f}\\
\texttt{supplement-r23.tex} & \texttt{e5ebe9e4cfe569e2\ldots{}4f97bbf0}\\
\texttt{supplement-r44.tex} & \texttt{20a4fb59da386420\ldots{}4b044d5b}\\
\texttt{coverage-proof.tex} & \texttt{c0352de85f15d96f\ldots{}d4440be3}\\
\texttt{leverB-lemma.tex} & \texttt{5f5ba38d9b56ee46\ldots{}a67342d7}\\
\end{tabular}
\end{center}
The full digests are in the release file \texttt{frozen/SHA256SUMS},
which also lists the frozen r44 ledger and checker. Rounds r10 to r44 are
in the cumulative frozen supplements \cite{Sr}; each
\texttt{supplement-rNN.tex} contains rounds 03 to NN, and
\texttt{supplement-r44.tex} also contains the conditional rounds r24--r40.
The verifier \texttt{code/verify-t3.sh} replays the frozen ledgers and
checkers, including six r41--r44 entry points of the r44 files, against
the outputs that the audits recorded. The last two files
hold the public-row lemma and the coverage proofs used in
Section~\ref{sec:conditional}.

\section*{Acknowledgements and credit}
\addcontentsline{toc}{section}{Acknowledgements and credit}
\paragraph{Authors.} Diana Sulmone; Astra (GPT-6.2 Astra), first among AI
authors.
\paragraph{Contributions.}
\begin{itemize}
\setlength{\itemsep}{1pt}
\item \emph{Direction.} Diana Sulmone directed two separately configured
AI agent systems.
\item \emph{System coordination.} Jarvis, Diana Sulmone's self-hosted
home AI system.
\item \emph{AI coordination.} Claude Opus 5.5.
\item \emph{Mathematics, code and text of the T3 rounds.} The researcher
agent GPT-6.2 Astra; the checker agent GPT-6.2 Sol.
\item \emph{Audits.} GPT-6.2 Astra through Codex.
\item \emph{Committee review.} GPT-6.2 Astra, Gemini 4 Carbon and Claude
Fable 5.2.
\end{itemize}
\paragraph{Source descent.} The KeyBreak Cryptanalysis Agent developed
the source factoring algorithm and its estimates \cite{kb}. KeyBreak
states that its descent builds on the factoring-connection manuscripts of
Kasper Nielsen, written with Claude agents, which give the multilevel
descent weights, the private-root construction, square certification and
recursion \cite{kn}. The pinned grh-lean project credits Levent Alp\"oge
and Claude for the original proof, and the Anthropic team and Claude for
the shorter proof \cite{grhlean}. No human referee has reviewed this work.

\appendix
\section{A second proof of estimate (6)}\label{app:six}
This appendix reproduces a proof by the independent reviewer system
\cite{orderwindow}. It gives estimate (6) of Section~\ref{sec:r08} under RH
without Younis's short-interval theorem, bound (7) or the finite Euler
product, with at most $X^{1/2+o(1)}$ exceptional integer centres. The text
below is the reviewer's, adapted only for notation: its displayed equations
(1) and (2) are numbered (A.1) and (A.2) here. The full note, including a
Dirichlet-GRH variant in unit classes and the reviewer's audit of the
proof in Section~\ref{sec:r08}, is in \texttt{review/reviewer-order-window/}.
An independent AI audit confirmed both proofs (verdict SIX-CONFIRMED)
\cite{batch19}. Both are AI-generated and AI-reviewed. Both await human
review. Lean checks the Appendix A route from three stated premises
\cite{leansix}.

\subsection*{A local lower bound by prime products}
\begin{theorem}\label{thm:sixalt}
Assume RH. Put $t_X=\sqrt{\log X\log\log X}$ and $y=\exp(\lambda t_X)$, where $0<\lambda_-\le\lambda\le\lambda_+<\infty$. Fix $0<\theta<1$. Except for at most $X^{1-\theta+o(1)}$ integer centres $n\in[X,2X]$, the interval
\[
 (n+2,\ n+n^\theta/2)
\]
contains at least $X^\theta\exp(-(1/(2\lambda)+o(1))t_X)$ distinct integers of the form $2p_1\cdots p_k$, where the odd primes are distinct, all belong to $(y^{1-o(1)},y]$, and $k\sim\log X/\log y$. The error envelopes are uniform over the given compact $\lambda$ range. One exceptional set at each $X$ suffices simultaneously for the whole compact $\lambda$ range.
\end{theorem}
In particular, $\theta=1/2$ and $\lambda=3/4$ give precisely the required logarithmic density, order congruence $2\bmod4$ and interval in (6), with at most $X^{1/2+o(1)}$ exceptional integer centres. This implies the stated $O(X^{5/6})$ exceptional-prime bound.

\paragraph{One prime on a log scale.}
Take $L=\log(X/2)$, $d=\log\log X$, $k=\lceil(1+2/d)L/\log y\rceil$, $a=L/k$, $w=a/d$. Then $a+w\le\log y$ eventually, $a-w=(1-o(1))\log y$, $w\to\infty$, and $ka=L$. Fix a nonnegative, even, smooth unimodal density $\phi$ supported in $[-1,1]$. Form the positive discrete measure $\mu$ on log primes with weights
\[
 b_p=\frac{\log p}{wp}\phi\left(\frac{\log p-a}{w}\right).
\]
Compare it with the continuous probability density $w^{-1}\phi((u-a)/w)\,du$, denoted by $\nu$. With the transform convention $e^{-itu}$, uniformly for $|t|\le X^2$,
\[
 |\widehat\mu(t)-e^{-ita}\widehat\phi(wt)|\le E_X,\qquad
 E_X=\exp(-a/2+O(w+\log\log X)).
 \tag{A.1}
\]
Here and below bounds with absolute constants can depend on the fixed test functions. To verify (A.1), first include the prime powers with von Mangoldt weights. In the smooth explicit formula the Mellin transform at $s$ is
\[
 \frac1w\int_{a-w}^{a+w}\phi((u-a)/w)e^{(s-1-it)u}\,du .
\]
The pole at one gives $\widehat\nu(t)$. For a nontrivial zero $1/2+i\gamma$, integrate twice by parts in the oscillatory factor only, retaining the trivial bound for $|\gamma-t|\le1$. The absolute contribution is $\ll e^{-(a-w)/2}(1+|\gamma-t|)^{-2}$, since $w\ge1$. Summing uses $O(\log(2+|v|))$ zeros per unit ordinate interval near $v$. The sum is $O(e^{-(a-w)/2}\log(2+|t|))$. The trivial zeros contribute $O(\sum_{m\ge1} e^{-(2m+1)(a-w)})$. Removing prime powers of exponent at least two costs $O((1+a)^3e^{-a/2+3w/2})$, by counting powers up to $e^{a+w}$ and using $p^{-j}\le e^{-a+w}$ on the support. All these errors fit (A.1). This application uses the explicit formula as an identity for each smooth compact test, estimating its transforms uniformly rather than assuming a test-dependent error constant is uniform. See \href{https://people.maths.ox.ac.uk/greenbj/papers/primenumbers.pdf}{Green, \emph{Prime Numbers}, Theorem 7.1}. In particular $\mu(\mathbb R)=1+O(E_X)$ and $\max_p b_p\le e^{-a+O(w+\log a)}$.

\paragraph{Distinct products, with separated frequency ranges.}
Let $\mu_k^\circ$ be the push-forward under addition of $k$ copies of $\mu$, keeping ordered tuples of distinct primes only. Let $T_0=e^{a/8}$. At $|t|\le T_0$ telescoping the ordinary powers in (A.1) costs $O(k E_X(1+E_X)^{k-1})$. Removing all repeats costs in total mass at most $\binom{k}{2}(\max b_p)(1+E_X)^{k-1}$. Since $k$ is polynomial in $\log X$ and $w=o(a)$, the low-frequency $L^1$ error between $\widehat{\mu_k^\circ}$ and $\widehat\nu^k$ is $e^{-(3/8+o(1))a}$ or smaller.

For $T_0\le|t|\le X^2$, six integrations by parts give $|\widehat\phi(wt)|\ll(w|t|)^{-6}$. Thus $|\widehat\mu(t)|\le e^{-a/2+o(a)}$. One must treat repeated primes on this scale before applying Plancherel. The distinct-index expansion is the sum over permutations of $k$ letters, with sign, of the product over cycles of length $j$ of
\[
 H_j(t)=\sum_p b_p^j e^{-ijt\log p}.
\]
This is the standard cycle expansion for $k!$ times an elementary symmetric function; it also follows by inclusion-exclusion on equal-index partitions. For $j=1$ we have the preceding bound. For $j\ge2$, $|H_j|\le(\max b_p)^{j-1}(1+E_X)\le e^{-ja/2+j\,o(a)}$ uniformly since $j-1\ge j/2$. Finally $\log(k!)=o(\log X)$. Summing all permutations gives
\[
 |\widehat{\mu_k^\circ}(t)|+|\widehat\nu(t)|^k\le X^{-1/2+o(1)}
 \qquad(T_0\le |t|\le X^2).
 \tag{A.2}
\]

\paragraph{Short intervals.}
Fix a smooth nonnegative density $\psi$ supported in $(1,2)$, and put $\delta=X^{\theta-1}/64$. For a measure $\omega$ use the density estimate $D_\omega(z)=\int\delta^{-1}\psi((u-z)/\delta)\,d\omega(u)$. The continuous density of $\nu^{*k}$ is even unimodal about $ka$. This follows by convolution of symmetric unimodal densities, or by their representation as mixtures of centred intervals. Its variance is at most $k w^2$ and its supremum at most $\|\phi\|_\infty/w$. Chebyshev gives at least $3/4$ of its mass within $2w\sqrt k$ of the centre. The central interval of radius 3 has mass $O(1/w)$. By unimodality the density everywhere within 3 of the centre is consequently at least $c/(w\sqrt k)$. Thus for $X\le x\le 2X+1$ and $z=\log(x/2)$, $D_{\nu^{*k}}(z)\gg 1/(w\sqrt k)$.

For $D_{\mu_k^\circ}-D_{\nu^{*k}}$ the low-frequency piece is uniformly $o(1/(w\sqrt k))$ by the $L^1$ bound. Beyond $X^2$ the mass bound $(1+E_X)^k=O(1)$ and the rapidly decreasing $\widehat\psi(\delta t)$ give the same conclusion (for example use four integrations by parts). In the middle, (A.2) and Plancherel bound the squared $L^2(dz)$ norm by $X^{-1+o(1)}\int|\widehat\psi(\delta t)|^2dt=X^{-\theta+o(1)}$. Except on a set of real $x$-measure $X^{1-\theta+o(1)}$, the discrete density is therefore $\gg1/(w\sqrt k)$. This step only uses the low-frequency error pointwise; incorrectly demanding a power of $X$ from that error would invalidate the proof.

For a good centre the contributing integers $h=2\prod p_i$ lie in $(xe^\delta,xe^{2\delta})$. Each distinct $h$ has exactly $k!$ orderings and each ordered tuple has weight at most $(C a/w)^k O(1/X)$. The kernel costs at most $\|\psi\|_\infty/\delta$. The resulting lower bound for the count is
\[
 \gg \frac{X\delta}{w\sqrt k\,k!}\left(\frac{w}{Ca}\right)^k .
\]
Now $\log k!=(1/(2\lambda)+o(1))t_X$, $k\log(Ca/w)=o(t_X)$, and $\log(w\sqrt k)=o(t_X)$. All estimates above are uniform for compact $\lambda$ as claimed. For an integer $n$ whose $[n,n+1)$ contains a good $x$, the window is contained in the theorem's interval: $x\delta\to\infty$ and $x(e^{2\delta}-1)+1<n^\theta/2$ eventually. The other disjoint unit intervals consume their total length in the exceptional set. Finally $k$ has only $O(\sqrt{\log X})$ possible integer values on the compact $\lambda$ interval. All measures and comparisons depend on $\lambda$ only through this integer. Taking the union over these values costs $X^{o(1)}$ and gives a simultaneous exception set. This proves the theorem.

\section{Multitape implementation}\label{app:multitape}

The largest files in round r44 are the retained relations, the sparse
matrix and the expanded field products. During a failed raw trial the
machine touches none of them. The following construction prices head
motion on a fixed number of tapes. It uses the counting, height and
success estimates already used for r44.

\begin{lemma}[Compilation of sorted streams]\label{lem:mtstreams}
Fix a finite program with a fixed number of named streams, scratch
streams and stacks over a finite alphabet. Streams have end and record
markers. Bulk operators start at a specified end or at the current head.
Charge a transfer to another position by the distance traversed. Let
$w\ge1$ include the width of a record, its key and its delimiters.
The following are sufficient charges, up to absolute constants.
\begin{enumerate}
\item Scan, copy, append, rewind or erase $s$ cells for $1+s$.
Push or pop an $s$-cell activation record for $1+s$. Read $r$ fresh
coin bits for $1+r$. Charge one for a branch or loop iteration.
\item Sort $m$ records of maximum width $w$ for
$(1+m)w(1+\lceil\log_2(1+m)\rceil)$. Merge two sorted lists of total
length $m$ for $(1+m)w$. For a dictionary with one value per key and a
sorted stream of queries, charge the same merge cost, including the
width of the answer, once per input or output record.
\item For integers of at most $s\ge 1$ bits, charge $O(s)$ for
comparison, shifts of an $s$-bit buffer and addition, $O(s^2)$ for
schoolbook product or quotient with remainder, or
$M(s)=O(s\log(2+s)\log\log(4+s))$ for fast multiplication.
\end{enumerate}
Recursion accesses only the top frame. A call that saves an additional
file pays for its length and for restoring it. A fixed program may
also use local computations on $\operatorname{poly}(n)$ bits at
$\operatorname{poly}(n)$ steps per charged operation, with a single
fixed polynomial for the program. If a run on an $n$-bit input has
total charge $T\ge n$, a fixed $k$-tape Turing machine executes it
in $O(T\operatorname{poly}(n))$ steps with the same decisions on the
same successive requested bits.
\end{lemma}

\begin{proof}
Use a head per live stream or stack and a fixed pool of scratch heads.
Scan and copy one symbol per step. Leave stack heads at the free ends
and delimit frames in push order. On pop read back to the preceding
marker. A push or pop crosses only its own frame. For sorting,
distribute singleton runs alternately onto two tapes. Merge successive
pairs onto two output tapes, alternating the output run. Buffer the two
front records on scratch, compare their keys, emit the smaller, and
replace only that record. For equal keys, emit from the left run. Boundaries of
runs are marked. An unpaired run is copied. Rewind the tapes and
interchange the two pairs. Each comparison, emission and head return
within the two buffers costs $O(w)$, and one pass and its rewinds
cost $O((m+1)w)$. The number of runs falls to its half rounded up on
each pass. For the dictionary join hold one value until all queries
with its key have passed. Emit a missing-value flag when appropriate.
A query ordinal permits restoration of order by a second sort. A
many-to-many expansion must pay separately for all emitted pairs.

Align signed magnitudes on scratch tapes. Carry or borrow needs one
pass, and a shifted row add or a trial subtraction for one quotient
bit needs $O(s)$ moves, including the head returns. There are $O(s)$
such rows or bits. For $M$ use the fixed multitape
Sch\"onhage--Strassen multiplication theorem \cite{ss71}, including
workspace and tape rearrangements. A scan of a local array of
polynomial size in place of any indexed access within it adds at most
a polynomial factor. Head positions of suspended streams survive
calls. The finite control contains the operator routines and return
labels. A larger fixed alphabet has a fixed-width encoding over four
symbols with constant simulation overhead. Initialization and output
are scans, with output volume charged. Summing these bounds proves
the assertion. A physical transition counter can interrupt any primitive,
including a sort pass or a multiplication, without finishing it. For fixed $D$,
$\log (n+1)^D=O(\log n)=o(\Lam)$.
\end{proof}

\paragraph{Quantities used in the inventory.}
Write $L[c]=\exp((c+o(1))\Lam)$, $h=C_{\rm col}+1=L[b]$,
$A=A_{\rm occ}$ for the retained occurrence bound, and $H$ for the
expanded height called $L$ in (H.30) of \cite{kb}. Both $A$ and $1+H$
are at most $L[b]$. Let $s_A$ count nonzeros after cancellation.
For this paragraph and the table, $P$ denotes an unspecified fixed
polynomial in $n$, and $P_s$ is the total pending rebate at the start
of a draw (the quantity $P$ in (115)--(116)). Write $o_b=b+\xi$,
$c_b=b+2\xi$, $J=\cBest-c_b$. Row indices are zero-based indices of
\texttt{Round44.charges} \cite{leanmargins}. The proof uses the actual
integer quotas inside the $L[c]$ bounds. In particular, the old
visit multiplier $\exp(O((\log n)^2))$ and the $2^{O(d)}$ arithmetic
in the root procedure already belong to the corresponding budgets.

\begin{small}
\setlength{\tabcolsep}{3pt}
\newcolumntype{V}[1]{>{\raggedright\arraybackslash}p{#1}}
\begin{longtable}{@{}V{.17\linewidth}V{.37\linewidth}V{.22\linewidth}V{.16\linewidth}@{}}
\toprule
Step & Tape operations & Work or coefficient & Row and source\\
\midrule\endfirsthead
\toprule Step & Tape operations & Work or coefficient & Row and source\\
\midrule\endhead
Preprocessing, base, setup & Increment trial divisors, generate base primes in order,
scan local coefficients and compute the integer schedules. &
$BP$ for a base enumeration, $2^{O(d)}P$ for field setup & 4, H.1, (29)\\
Small-divisor batch & Count through $z_y$, then generate odd prime
powers in order and apply checked genus-two formulas to the current point. &
$z_y 2^{\lceil1.01 k_y\rceil}P$, coefficient $2.01T_{\rm grid}$ &
12, H.3, (115)\\
Shape and lower stages & Pad the private block, reduce the public
rectangular lattice, enumerate prime powers, split a cofactor stack,
verify and count each prefix. &
$o_b+P_s$, $o_b+P_s+e$, $o_b+(D_0+1)e+r_2$ &
15,16,18, (116)--(118)\\
Residuals and admission & Divide, check size, count invocation,
run fresh capped calls, verify prime lists and the full coordinate. &
$o_b+(D_0-B_0)e+r_1+r_2+au_1$, $o_b+r_2+au_2$, $o_b$ &
17,19,11, (116),(119)\\
Old raw points & Invert a sampled rank by Euclidean floor sums, form
values and cheap gcds, run the rational test, stream verified local factors. &
$c_b+J_i$, $i=$ near, far, top &
0--2, H.2--H.4, (29)\\
Old algebraic recognition & Test only on rational opportunities,
carry prime and slope on the stack, use bounded H.3 or top ECM and
the H.3 cleanup. &
$c_b+a_i+v_i$ (public test price) &
3,13,14, \cite[\S13]{S09}\\
Auxiliary bank & Try the stored fields in order per demand.
Sample the entry and all ideal boxes locally and keep successful atoms. &
$c_b+J$ raw, $c_b+3J/4$ recognition at each box &
20--97, (28), r44\\
Probes & Draw candidates, power and split polynomials, sort and check
the short root list, select its sampled rank. &
$P$ in total & 8, H.22--H.26, \cite{S05}\\
Retained signs & Scan probes of the atom's field, compute Jacobi
symbols, stream expanded operands in blocks when needed. &
$AP$ on local atoms, at most $A(1+H)P$ expanded &
9,10, H.27, \S\ref{sec:fast}\\
Registration & Append public labels, sort by key, number the columns,
sort by row and column, reduce parity, pad missing indices by zero. &
$(A+h)P$ for sparse registration, within $L[2b]$ &
5, E.27, H.21\\
Dependence & Distribute vector bits by source index, sum by destination,
scan observer vectors and Euclidean polynomials. &
$O(\bit(8h)h(s_A+h)P)$, coefficient $2b$ &
6, \cite[\S13]{S09}\\
Products and root & Group selected occurrences by field, expand in its
power basis, lift modulo powers of two, verify the exact square and
evaluate at the common residue. &
$P[A M(P(1+H))+2^{O(d)}(1+H) M(P(1+H))]$ &
7, $35b/17$, \cite[\S9]{R}\\
Gcd, restart, output & Scan the selected private slots by public position,
multiply modulo $N$, verify gcd, advance persistent divisor, push children. &
$hP$ on extraction, $P$ per controller visit plus paid cleanup &
7 and control, E.5, (112)\\
\bottomrule
\end{longtable}
\end{small}

\paragraph{Local searches and storage.}
All grid constants are fixed before reading $N$. Store caps in binary,
form degrees and integer roots by power comparisons, and use the
integer $k_y$ of (H.5) for scalar schedules. A base list, if needed,
is generated by testing successive integers for primality in
polynomial bit time. Polynomial-time work on polynomial-size data
transfers to tapes with polynomial cost even by a full scan per
access. This applies to deterministic primality, perfect powers,
rational interval arithmetic in the bounded Gaussian sampler,
discriminants and planar Gauss reduction. For the irreducible parity
polynomial, enumerate binary candidates successively with polynomial
local work per candidate. Trial division through $B(v)$ would be too
expensive at r44. Its small-divisor branch uses one first-node
H.3 batch at $y=\min(N-1,\max(B(v),2^{E_m}))$ with its own initial
trial divisions. $T_{\rm grid}=.73778$ is the terminal grid scale.
The actual smoothness tests in a search produce the certified prime
lists. A prime's comparison with $B$ and its divisibility in the
exceptional integer decide its class locally. A good small ideal is
named by field, prime and slope. No raw trial searches the base list.

In H.2 the prefix count at a proposed ordinate is a fixed sum of
Euclidean floor sums on polynomial-bit integers. Binary search is on
the ordinate, recomputing the count at each comparison. Save the
numerical parent, field, slope, signed atom, sibling list, counters
and next trial number in a frame. H.15 counts raw draws, algebraic
invocations after rational acceptance, and launched candidates
separately. For H.3 use a stack of verified factors, the bounded
Cantor formulas (H.10)--(H.14) and successive prime powers. For ECM
use affine addition with checked gcds and binary scalar multiplication
on the current curve. In either case a scan through the scalar cutoff
$z$ produces its prime powers at cost $zP$ per trial, including the
preliminary divisor scan in the node budget. The two-branch factor
tree has $O(n)$ nodes. At the public top harvest above $U$ with ECM
and finish the residual leaves with H.3 at $U$ as in \cite[\S13]{S09}.
For cutoffs $\log y=O(\Lam)$, the H.3 cost is $\exp(o(\Lam))$ per
invocation and is included in the raw or recognition budget at those
cutoffs. In the table, $J_i$ and $a_i$ are the raw joint and
algebraic point prices. For old recognition, $v_i=0$ near the base,
$v_i=(201/100)\,u_{\rm far}$ for the far H.3 cutoff, and
$v_i=(l+t')u_{\rm top}$ for the top ECM cutoff. Here $u_{\rm far}$ and
$u_{\rm top}$ are the ledger's upper endpoints
\texttt{farLedgerHi} and \texttt{topLedgerHi}.
Indeed $\sqrt{\log U\log\log U}=o(\Lam)$, so (H.5) at $U$
contributes zero coefficient even though this cleanup can exceed a
polynomial in $n$.

Perform depth-first search in the original retry order. Each child
gets its prime, slope and field from the just-verified factorization.
It returns to its suspended parent at the stack head. Terminal and
pass-through edges use the same rule. No global cache is required:
the quotas in H.4 count uncached calls. Retain reusable local factor
lists with their candidate. Keep a separate append tape for provisional
atoms, mark candidate boundaries, and discard a failed suffix by
rewinding to its marker. Each discarded cell pays for its erasure
from its own earlier write. A successful suffix is committed by popping
a boundary on the control stack. For example, keep the current append
length on a counter tape and the saved length in the frame. Rewind
their difference on failure, leaving the committed prefix undisturbed.
The counter widths are polynomial because the binary logarithms of
the visit and raw quotas are polynomial.
An ancestor need never copy a descendant's file. Private roots
are fixed-width separate slots and each duplicate retained row gets
a fresh slot. During raw trials leave retained file heads parked.

The bank has at most $n$ auxiliary proposals, each with polynomial
description and a polynomial short-probe table. Sequentially trying
these fields, including failed fields and the capped retries in each
initialized field, is priced in \cite[(28), \S49]{Sr}. A theorem about
coverage of every $p\le B(v)$ does not construct that directory.
The rational entry uses its rational slope with two area debits.
Each of the 38 ideal levels uses the slope in the same field with its
own parent debit. Failed prefixes count in the bound
$39(1+q_s M_c)^{38}$ on nodes per try. The old depth is $O(\log n)$,
with at most $q_sM_c$ children per node counting retries. These bounds
already multiply local quotas. Attaching the signed results to the
provisional rows costs one append per output occurrence. Signs,
multiplicities and the discovery of exceptional labels all survive
this representation.

\paragraph{Long files.}
For each retained public occurrence emit its tagged entries for rational
sign and prime parities, field occurrence and good small ideals, shared
norm signs and prime parities, and the field's probe columns. The latter
are computed only on retained data. Propagate the verified signed
multiplicities and field factors from the substitutions (13).
Number sorted keys and cancel equal row--column pairs modulo two.
E.27 identifies earlier entries of a newly discovered column as zero.
A capacity check after sorting suffices. Count the retained rows without
rescanning them on each raw attempt. Selecting a public dependence
or reading a private slot by index is a batch operation: sort its
support by public row number and scan the public rows or private slots
in physical order. For the latter operation use only the public
selection bit, after verifying the public square. No comparison,
deduplication or data-dependent addressing uses a private root.

For clarity, the solve is the scalar-projection Wiedemann variant
of \cite[\S13]{S09}. Treat the transposed, padded matrix as triples
(source, destination, bit). For a product, merge its source-sorted
triples with the complete input vector, sort contributions by
destination, xor each group, and merge with the index stream
$0,\ldots,h-1$. This includes zero components. Induction on the
Krylov index now gives exactly $wA^jv$ by dot-product scans for
$0\le j<2h$. There are $\bit(8h)$ observers. Store vectors and
scalar streams in sequential order. For each sequence use extended
Euclid on its reversed polynomial and $X^{2h}$ as in the source,
including the zero-stream case. The sum of the quotient degrees and
the number of divisions are $O(h)$ by degree decrease. Each shifted
xor of a remainder or Bezout coefficient costs $O(h)$, so each
observer uses $O(h^2)$ extra work. Polynomial gcd and lcm satisfy
the same quadratic bound per observer since all recovered polynomials
divide the degree-$h$ vector annihilator. Horner products construct
the candidate, followed by the nonzero test and one checking matvec.
The source bound is $s_A\le h\exp(o(\Lam))$. Thus the complete solve,
including logs for sorting and fresh bits, fits row 6. Dense Gaussian
elimination in KeyBreak H.9 has a different price.

For the integral root use \cite[\S9]{R} with the multiplier in
Section~\ref{sec:fast}. There are $\operatorname{poly}(n)$ power-basis
coefficients per operand. Even a full sweep to locate a coefficient
costs only $P(1+H)$ moves, absorbed in one expanded multiplication
allowance. Stream the selected atoms and the rational exponents.
Construct the cleared product and the derivative correction of E.4.
For each field strip the common power of two and handle zero directly.
H.1 prescribes an irreducible reduction modulo two and an odd leading
coefficient also in each initialized bank field. The monic transform
has the same reduction, so the residue ring modulo two is a field. For a unit target, any two
roots $x,y$ modulo $2^t$ agree modulo two and the two quantities $x+y$ and $x-y$ cannot both vanish
modulo four, since their difference is $2y$ for a unit $y$. Their product
vanishes modulo $2^t$, so the roots agree up to sign modulo
$2^{t-1}$ for $t\ge3$. Hence at most $2^{d+1}$ survive a level.
Stream each survivor and its $2^d$ next digits to the next tape,
testing by squaring and truncation. Use exhaustive search at the first
two levels. There are $P(1+H)$ levels by the coefficient-height bound.
At final precision center and square exactly, including on false
targets. Reduce expanded coefficients modulo $N$ by scanning into
an $n$-bit remainder. Check units and the reconstructed modular square.
Summation over the polynomial-size bank is absorbed in $P$.
Since $M(s)=O(s^{18/17})$, this gives the frozen $35b/17$ charge.
The logarithmic form of $M$ even gives coefficient $2b$.

\paragraph{Timers, randomness and restarts.}
For each lower stage and each residual keep a binary invocation
counter (116). There are a fixed number of counters, and every cap has
polynomial bit length. A full scan of this vector fits $P$ per test.
Abort before work on overflow. After the exact division and size
gate, start a clean copy of the fixed submachine. Store the slice
$T_j=2^{\lceil au_jd\bit(n)/\kappa\rceil}$ in binary. Decrement once
per simulated transition. Check halting also at the last permitted
step. This takes $O(1+\log T_j)$ moves per transition. At interruption
clear only the visited scratch span (mark extrema as they are reached)
and rewind its heads, for $O(T_j+n)$ cost. A timeout discards that
copy. At most $n$ fresh slices are tried on the reached side, and both
timeouts and final verification are charged. Complete and verify
side one before claiming its rebate on side two. The two timers are
successive, with $a=1.94326$ and the two different $u_j$ of (119).

Compile the fixed calls from the bottom up: r20 has the one-bank
search and the bounded-genus split race, r22 calls r20, r42 calls
r22, and r44 calls r42. The bank depth and private grid change by
fixed constants only in these machines. Hybrid R at r22 checks both residual sizes before either r20 call,
using (35)--(36) for both. The fixed auxiliary cleanup depths at r20,
r22, r42 and r44 are respectively 119, 37, 36 and 38. R42
uses the ordered two-coordinate schedule (116) with its own gates.
A scheduled race alternates elementary transitions on disjoint fixed
tape sets. Preserve the heads and control state of the inactive
machine. This gives constant overhead per transition for a fixed
number of competitors (cf.\ \cite[Lemma 7.1]{kb}). Separate work
tapes for the fixed nesting of timers avoid saving a large parent
relation file. Within one version use a stack of pending verified
integer factors: an ordinary factor split ends the current epoch
before either child starts. No additional tape set per cofactor is
needed.

Suppose a child of size $x\le N^{\mu}$ has the already established
expected tape cost $L_x[c]$. For any fixed excess in its exponent,
apply the bound beyond its threshold, and take the maximum expectation
on the finite initial segment. Monotonicity and
$\Lam(N^\mu)/\Lam(N)\to\mu^{1/3}$ give a uniform upper bound
$\exp((c\mu^{1/3}+o(1))\Lam(N))$. The strict timer inequalities
$\cexact{r20}<1.947$, $1.94571<1.94572$, and $7773/4000<1.94326$, together with the dyadic
upper endpoints, imply timeout probability at most $1/2$ eventually
by Markov's inequality. Control overhead of the parent sits outside
the simulated child's transition count. The factor $n$ and this
overhead are polynomial. Conditional on past public history each new
slice has the same fresh-bit law. The union bound at r44 is
$2R_s2^{-n}=o(1)$.

Use one one-way random tape. At each requested draw take the next
unused bit, retaining it in a local register if needed. Conditional
on every finite history this bit is fair. Induction on finite
histories gives exactly the joint law of fresh private blocks, public
proposals, observers, and restarted computations. Unused branches consume no bits. Simulators can ignore a coin on deterministic steps.
The initialization and clearing of a private $n$-bit register use a
fixed polynomial schedule, padded as in E.5. All subsequent scheduling
and tape movement before the private product use only public data
and fresh coins. Thus the conditional root-fibre argument still
applies, including for duplicate public records.

\begin{theorem}[Paper-level multitape bound for r44]\label{thm:mtr44}
The r44 program runs on a fixed multitape Turing machine within its
ledger costs up to $\exp(o(\Lam))$. Hence Theorem~\ref{thm:main}
holds without assuming the multitape refinement, under its stated
number-theoretic premises and supporting results.
\end{theorem}
\begin{proof}
The table and the tape constructions supply a polynomial overhead on
the full work budgets for each of the 98 tags. Take their finite sum.
For the fixed grid $b=.85058$, $\xi=10^{-8}$, the 39 raw auxiliary
prices equal $c_b+J=19431417/10^7$. All other prices fit below it
by the r44 ledger. The fresh-epoch success argument of (116)--(119)
therefore gives the same bounded expected number of epochs at each
large composite. On other tapes every finite epoch ends and a
persistent trial divisor eventually splits the cofactor. Deterministic
primality and perfect-power tests and exact proper-divisor checks
give correct leaves. There are at most $2\lfloor\log_2 N\rfloor-1$
visits with multiplicities. Apply the uniform smaller-input bound
and sum conditional expectations as in (112). This preserves the
exponent for each fixed input.
\end{proof}

\paragraph{Scope of the Lean interface.}
The paper theorem constructs a particular machine for the frozen
algorithm. In \cite{leanstep3}, \texttt{MultitapeRefinement} asks for
one machine, one measure-preserving tape map chosen before the input,
and a pointwise inequality against the natural-number bill of
\texttt{factorR44 S} on the paired tape, with exactly the specified
ordered output. The stream lemma supplies this kind of pointwise
estimate against a stream bill. In the exact interface, with $E=\texttt{factorR44}\ S$, the target is
one $M,\phi,c,k$ such that $\phi$ preserves the fair product measure
and for all $N\ge2,\omega,fs$ with $\texttt{output}\ E\ N\ \omega
=\texttt{some}\ fs$, some halting time $t$ satisfies
\[
 t\le c(n+1)^k(1+\texttt{totalCost}\ E\ N\ \omega),\qquad
 \text{tape 1 of }M(N,\phi(\omega))\text{ at }t
 \text{ holds }\texttt{encodeList}(fs).
\]
The tagged upper budgets do not imply that per-run inequality. For
example, the natural divisor scan in \texttt{ecmTree} reaches a
successful \texttt{smallFactor} branch before the first charge
proportional to its cutoff. The stream construction uses the paper's
full per-node allowance there. Relating the particular stage
implementations to their bills and supplying the single tape map for
the indexed epoch slices remain open.

\end{document}